\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{A path length threshold for polynomiality in quiver radicals}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  For a projective representation of an acyclic quiver, does the number of commuting pairs in the radical of its endomorphism algebra depend polynomially on the field size? We prove this through path length four. At length five polynomiality still holds with multiplicities all one. Increasing a single multiplicity to two suffices to encode the point count of any prescribed affine scheme of finite type over the integers. With all multiplicities one this becomes possible at length six. In both constructions the decoder tolerates an unknown joint restriction on the diagonal blocks provided it admits a common scalar pair. A separate construction makes the radical count polynomial for every smaller multiplicity vector including the given one, while allowing nilpotent diagonal blocks on just one operator restores universality. The results give counterexamples to three conjectures of Hennecart and Perry and two of Mozgovoy.

\end{abstract}

\section{When does one extra dimension change the answer?}

Higman asked whether the conjugacy class count of upper unitriangular matrices is polynomial in the field size. Nilradical~\cite{nil} reports failure at size forty. The corresponding commuting-pair problem for strictly triangular matrices is the case of a chain. Replace the chain by an acyclic quiver. Hennecart and Perry~\cite[Conjectures 3.1, 5.1 and 5.2]{prior} ask about radical pairs, pairs with one unrestricted operator, and whether polynomiality for all smaller multiplicities including the given one is equivalent for these two counts. We give counterexamples to all three conjectures independent of the chain result.

At length five an arrow can have two steps on each side. Each side then carries three quadratic monomials, enough to describe a projective plane. We first use this plane to encode field arithmetic. We then prove the positive result through length four, where a cut at a vertex leaves only pairs of linear maps.

The following table concerns two operators in the radical. Length counts arrows. A polynomial entry applies to every quiver in that row. A universal entry means that for each prescribed system of equations we construct one quiver, independent of the field, whose count recovers the number of solutions. The construction may use parallel arrows.

\begin{center}
\begin{tabular}{lll}
Longest path & Multiplicities & Radical count\\
\hline
At most four & Arbitrary & Polynomial\\
Five & All one & Polynomial\\
Five & One doubled vertex, rest single & Universal\\
Six & All one & Universal
\end{tabular}
\end{center}

The last two rows are existence statements. A path of length five alone does not force an irregular count. The first universal construction explains why length five suffices. The final construction shows why a single double vertex suffices too. It shares the same two maps across every gate and uses only arithmetic tests that survive this sharing. The decoder uses two sums of digits of one count. One enforces the field equations. The other leaves every arithmetic test free while keeping the same module conditions. Their ratio cancels the unknown number of common scalar shifts.

The use of incidence to recover arbitrary point counts has precedents in the work of Belkale and Brosnan~\cite{motives}. Here we must read the answer from one unrestricted count for a fixed quiver, even when the diagonal blocks of one operator are free. Moving one dimension within each arm of a different construction separates polynomiality from universality on the same quiver. The first negative result is independent of the proof through length four. For the latter we use the Hall polynomial theorem of Deng and Ruan~\cite{hall} after reducing to pencils and tracking their shared parameters.

Halasi and P\'alfy~\cite[Theorems 2.4 and 4.4, Corollary 4.5]{pattern} already encode polynomial systems via ranks, pack rank data by replication and use an elliptic curve to obstruct finite polynomial lists for pattern groups of class two. In a quiver algebra distinct paths are independent basis elements. Identifying them would change the problem. Our one-query constructions preserve that constraint and work simultaneously for several diagonal choices. The separate simple scalar examples have a unique path for every comparable pair, so their path algebras are themselves incidence algebras.

Mozgovoy~\cite[Conjectures 1 and 2]{moz} considers commuting nilpotent pairs and absolutely indecomposable objects equipped with a nilpotent endomorphism, counting over extensions of a fixed field. With scalar multiplicities the nilpotent set equals the radical. The length-six example therefore applies to the first conjecture directly. The scalar threshold argument gives a simultaneous counterexample to both by an elementary special case of the generating series comparison in his Theorem~1.1.

\section{Reading equations from one fixed quiver}\label{sec:1}

Let \(k=\mathbb F_q\), let \(P\) be a sum of indecomposable projectives of an acyclic quiver with fixed summand multiplicities, and put \(A=\operatorname{End}(P)\) and \(J=\operatorname{rad} A\). For \(D=J,A,A^\times\) let

\[ C_D(q)=|\{(X,Y)\in D\times J:XY=YX\}|.\]

\begin{statementblock}{Theorem}{five}{Universality at length five}

Given a system of integer polynomial equations and inequations, one can construct a single acyclic quiver of longest path five with summand multiplicities in \(\{1,2\}\). From \(q\) and any one of its three counts \(C_D(q)\) one can recover the number of solutions over \(k\). Construction and recovery take polynomial bit time for arithmetic circuit input and binary \(q\). On any unbounded set of field sizes where that count agrees with a rational function of \(q\), the solution count also agrees eventually with a rational function.

\end{statementblock}

In particular some fixed quiver defeats every finite list of rational functions, even in one characteristic. This contradicts both the radical and the mixed polynomiality assertions of Hennecart and Perry. Their comparison conjecture requires a different example, given in the separation theorem below.

The reduction has three steps. A cut edge measures the dimension of a tensor product. A four-dimensional module and a five-dimensional module make this dimension test projective incidence. Finally parallel edges separate the desired summands by their powers of \(q\). We explain first why a single unrestricted count can expose so much information.

\subsection{Separating powers}\label{separating-powers}

Suppose that finitely many nonnegative integer counts \(h_i(q)<q^L\) occur in

\[               \sum_i h_i(q) b(q)^{Li},\quad b(q)=q\ \text{or}\ q+1.\]

Base \(b(q)^L\) recovers each count. If the sum is rational in \(q\) along an unbounded set and \(h_i\le q^{L-1}\), each count is eventually polynomial there. Indeed divide by the highest power present. The tail is \(O(1/q)\). The polynomial part of the rational function at infinity differs from the leading integer count by \(O(1/q)\) and has bounded denominators. Hence it agrees eventually. Subtract and repeat. We use rational coefficients throughout. A rational function over any larger characteristic-zero field taking rational values at infinitely many integers can also be represented over the rationals by interpolation.

\subsection{What one arrow measures}\label{what-one-arrow-measures}

Use one matrix for each operator on every positive-length path, mapping the space at the start into the space at the end. Multiplication sums over splittings. This is the path basis description of \(A\) up to taking the opposite algebra. Positive-length terms give \(J\), since they form a nilpotent ideal with semisimple quotient. The length-zero blocks of \(Y\) vanish. Those of \(X\) are zero, arbitrary or invertible according to \(D\).

Build disjoint arms with a distinguished center at the cut. The numbers below are multiplicities. Each point label has a left arm, each line label a right arm, and every arrow between arms goes from left to right:

\[       1\longrightarrow 2\longrightarrow
       \boxed{1}\ \longrightarrow\
       \boxed{1}\longrightarrow 2\longrightarrow 2 .\]

We allow cut arrows also to or from isolated one-dimensional vertices on the appropriate side. Fix the commuting data within each side, including the maps on paths of length two. Read a right arm from its center out. Its three spaces together form a module \(N\) over \(R=k[x,y]\) via the block triangular operators \(X,Y\). Read a left arm backwards and transpose both operators to get \(M\). For a cut arrow at an interior vertex use just the suffix starting there in this reading order.

Every path crossing the cut has exactly one cut arrow. All matrices on paths through that arrow stack into two arbitrary maps \(U,V:M^*\to N\). Indeed the subpaths on either side are unique for the given endpoints. The only remaining equation for this arrow is

\[                 X_N V - V X_{M^*} - Y_N U + U Y_{M^*}=0.\]

Under the trace pairing the annihilator of the image consists of the \(R\)-maps \(N\to M^*\), equivalently the dual of \(M\otimes_R N\). Thus a cut arrow contributes independently

\[             q^{\dim M\dim N+e(M,N)},\quad e(M,N)=\dim_k(M\otimes_R N).\]

This calculation also applies in characteristic two.

Partition the cut arrows into a constant number of kinds. We can read the number of internal assignments giving prescribed totals of \(e\) in each kind. Before replication let \(s\) be the number of arrows and let \(B\) count the scalar entries available inside the two sides, including diagonals. Each \(e\le25\). Replace each arrow of kind \(i\), starting at zero, by \((B+1)(25s+1)^i\) parallel arrows. Divide out the known factors from \(\dim M\dim N\). The preceding separation argument applies with \(L=B+1\), since at most \(q^B\) assignments occur in total and the totals have distinct encodings in base \(25s+1\). No condition is imposed on the input pairs.

\subsection{From quadratic relations to incidence}\label{from-quadratic-relations-to-incidence}

Use coordinates \(u=x-\lambda,v=y\) for a scalar \(\lambda\), and put \(\mathfrak m=(u,v)\), \(E=k[u,v]_2\). This last space has basis \(u^2,uv,v^2\). The modules we want are

\[        H_W=R/(\mathfrak m^3,W),\quad W\subset E.\]

A point is a plane \(W\) in \(E\), viewed as a point in the projective plane of \(E^*\). A line is a one-dimensional space \(Z\) in \(E\). Their modules have dimensions four and five. Since tensoring cyclic quotients adds their ideals,

\[               e(H_W,H_Z)=3+\mathbf 1_{Z\subset W}.\]

We may prescribe incidences and nonincidences and leave all other pairs unspecified. Labels may coincide. Use one kind of center-to-center arrow for each of the two prescriptions, omitting unspecified pairs. We will ask for total four times the number of incidences and three times the number of nonincidences.

For \(D=J\), a scalar vertex measures \(\dim M/\mathfrak m M\) with \(\lambda=0\). Requiring this dimension to be one makes the whole arm cyclic, as \(\mathfrak m^3 M=0\). The two first images of a generator must span the middle space modulo the tip. Their further images must span the tip. This gives exactly the modules displayed above. For general \(D\) two difficulties arise. An eigenvalue can disappear from a tensor product, and a single module can admit several arm flags. We handle both without changing the quiver.

\subsection{Ensuring the incidence test is faithful}\label{ensuring-the-incidence-test-is-faithful}

First augment the incidence problem. A projective frame consists of four ordered points with no three collinear. Include the six joining lines and the three intersections of opposite sides. Specify the complete incidence and nonincidence table between these seven points and six lines. Each side carries its two endpoints and the intersection with the opposite side. These three points have distinct rows in the table. Every point lies on at least two lines with distinct columns. The table enforces precisely a frame with its uniquely determined additional objects, also in characteristic two.

Attach a separate copy of this table to every label, identifying only that label with a frame vertex or a side as appropriate. For each given point or line there are exactly

\[                   |\mathrm{PGL}_3(k)|/(q^2+q+1)\]

extensions to its table. Indeed the projective group acts simply transitively on ordered frames and transitively on each type of label. Write \(a\) for the total number of labels after attachment. Replace each point by \(b=3a+1\) copies with the same prescriptions. In a genuine configuration they agree, since each lies on two prescribed distinct lines.

Add one isolated scalar vertex on each side before drawing cut arrows. Join the two by one kind of arrow and ask for \(e=1\). Their \(X\) scalars must be equal to a common \(\lambda\). There are \(1,q,q-1\) choices respectively for \(D=J,A,A^\times\). Connect every arm vertex to the opposite scalar, orienting all arrows from left to right. For the tips, ask for the sum of their full dimensions, the maximum possible. This forces \(X=\lambda I\) on every tip. Use separate kinds for centers and middles. These measure the dimensions of the quotients by \(\mathfrak m\) for the whole module and its middle-plus-tip suffix \(S\).

Ask for totals one and two times the number of arms respectively. These two totals force both dimensions separately on every arm. In fact if the scalar on the center differs from \(\lambda\), the two dimensions agree, since passing to the generalized \(\lambda\)-space leaves only the suffix. Otherwise the center contributes one generator and its two images can remove at most two generators from the suffix. Thus the suffix dimension minus the whole dimension is at most one, with equality requiring center scalar \(\lambda\). Equality everywhere makes every whole dimension at least one. The first total now forces each to be one.

Let \(H\) denote the generalized \(\lambda\)-space of an arm. There \(u,v\) are commuting nilpotents, so the quotient condition makes \(H\) cyclic by successive substitution. Its suffix is \(\mathfrak m H\) and its first two successive quotient dimensions are \(1,2\). Write \(t\) for the dimension outside \(H\), at most one on the left and two on the right. Tensor products have no cross terms between the generalized \(\lambda\)-space and its complement, by coprimality of their annihilating polynomials in \(x\).

A left module has one of two forms. It is \(H_W\), or it consists of \(R/\mathfrak m^2\) and a scalar with \(x=\sigma\ne\lambda,y=0\). Indeed in dimension four the successive dimensions must be \(1,2,1\), so all relations beyond \(\mathfrak m^3\) are quadratic modulo \(\mathfrak m^3\). In either case the entire left module is cyclic, in the second case by the Chinese remainder theorem.

A complication now matters. A right complement of dimension two could contain two copies of \(\sigma\), giving tensor dimension five and compensating for a missed incidence elsewhere. To prevent this, add a final kind of arrow from every left center to every right middle vertex. Require total four per arrow. The tensor with this right suffix has dimension at most four, since the left module is cyclic. Equality means its annihilator kills the entire suffix. This holds for the desired modules since \(\mathfrak m^2\) kills their suffixes.

In consequence every right module is supported at \(\lambda\). Otherwise the complement is in the suffix, so every left module must be of the second form with the same \(\sigma\), and the complement is killed by \(x-\sigma,y\). The right module would then give dimension strictly greater than three on every pair in its column. This is impossible because each column has a prescribed nonincidence and every pair has dimension at least three from the common quotient \(R/\mathfrak m^2\).

Now each center pair has dimension at most four. Both prescribed totals are therefore attained only by meeting every single test. Every left module is of the first form because each has an incidence. A right module with \(\mathfrak m^3 H\ne0\) has successive dimensions \(1,2,1,1\). Modulo \(\mathfrak m^3\) it is some \(H_{W'}\), giving dimension four only against \(W=W'\). But its three incident frame points must have different \(W\)\textquotesingle s, as their prescribed rows differ within the frame. Thus every right module is \(H_Z\) as required.

\subsection{How many arm flags?}\label{how-many-arm-flags}

Fix a module of dimension \(d\) as above. On the standard arm the suffix is necessarily \(\mathfrak m H\), of dimension \(d-1\). Its tip \(T\) has dimension \(d-3\). The number of ways to write a given module in arm coordinates, per admissible tip in the abstract module, is

\[            F_d(q)=\frac{|\operatorname{Stab}_{\mathrm{GL}_d(k)}
              (T\subset\mathfrak m H)|}{(q-1)q^{d-1}} .\]

Indeed all flags of these dimensions are conjugate, and we divide the total number of adapted bases by the module automorphism count, the number of units in its cyclic quotient ring. The stabilizer is block triangular with block sizes \(1,2,d-3\). Thus \(F_4=(q-1)|\mathrm{GL}_2(k)|q^2\) and \(F_5=|\mathrm{GL}_2(k)|^2q^4\). In the radical case both operators lower the flag strictly and \(T=\mathfrak m^2 H\) is forced.

In the mixed cases \(v\) lowers the flag strictly and \(u\) preserves it. On the right the subspace killed by both \(u,v\) is exactly \(\mathfrak m^2 H\): a nonzero linear form has two independent products before quotient by the single quadratic relation. The scalar test on the tip puts it in this subspace, forcing equality. On the left \(v\mathfrak m H\subseteq T\) likewise forces \(T=\mathfrak m^2 H\) unless \(W=\langle uv,v^2\rangle\). For that one exceptional point the common kernel is \(\langle v,u^2\rangle\) and any of its \(q+1\) lines works. All choices are admissible for the unit case when \(\lambda\ne0\), since the diagonal blocks have only the eigenvalue \(\lambda\).

This is why we made copies. Divide the separated count by the scalar choices and by \(F_d\) for each arm. In the radical case the result is the desired number of augmented configurations. In the mixed cases it is

\[                         \sum_j h_j(q)(q+1)^{bj},\]

where \(h_j\) counts augmented configurations before copying with \(j\) point labels at the exceptional point. The flags on their copies are independent. Every \(h_j\le(q^2+q+1)^a\le q^{3a}\), so separation applies again. Sum the recovered counts and divide out the frame extensions. There are seven arrow kinds: scalar comparison, tips, centers, middles, prescribed incidences and prescribed nonincidences, plus the final all-pairs suffix test. The number of kinds is constant and all exponents and quiver sizes are polynomial in the input length.

For example over \(\mathbb F_2\) the seven point weights in the mixed case are six copies of \(24\) and one \(72\). All seven line weights are \(576\). One can check these numbers by enumerating the two block matrices with diagonal blocks \((0,U,0)\) and \((0,0,0)\), arbitrary two by two \(U\) and arbitrary strictly lowering blocks. Require commutation, quotient dimensions one and two, and all cubic products zero on the entire space. Sort by the kernel of the three quadratic images of the center basis vector. Testing the cubic products only on that vector would admit spurious components away from zero.

\subsection{Arithmetic in a projective plane}\label{arithmetic-in-a-projective-plane}

For completeness we give the exact count reduction to incidence. Start with a free ordered frame \(O,X_\infty,Y_\infty,I\). Use the three coordinate points for the origin and the two directions at infinity and put \(I=(1,1)\) in the affine chart. Enforce the frame by its side tests. Joins and intersections are expressed by two incidences each. In the following instructions each join uses distinct points and each intersection distinct lines, so there is exactly one choice of every auxiliary label.

Horizontal and vertical projections of \(I\) give the unit points on both axes. Their join meets infinity at \(D=[1:-1:0]\). Represent a variable by a finite point on the horizontal axis, excluding the line at infinity with one negative test. Projection along \(D\) transfers a coordinate between axes.

\begin{itemize}
\tightlist
\item
  To add, intersect the vertical through \((a,0)\) and the horizontal through \((0,b)\), then project along \(D\) to the horizontal axis.
\item
  To multiply, intersect the line through \(O,(1,b)\) with the vertical at \(a\). Project horizontally to \((0,ab)\) and transfer to the horizontal axis.
\end{itemize}

These instructions remain defined at zero and in characteristic two. Compare outputs by incidence or nonincidence with the vertical through the other value. Signed circuits may use differences of pairs of nonnegative expressions, with binary constants built by doubling. Thus there are exactly \(|\mathrm{PGL}_3(k)|\) times as many configurations as solutions. The number of instructions is linear in circuit size. The quiver has bounded path length, so its path count, matrix entry count and the bit lengths needed for recovery are polynomial in the explicit input length and \(\log q\). This proves the universality assertion.

\subsection{One obstruction in a fixed characteristic}\label{one-obstruction-in-a-fixed-characteristic}

Take \(x^3-x=y^2\) over \(q=3^{2h}\) with \(h\ge1\). The map \(x\mapsto x^3-x\) has kernel \(\mathbb F_3\) and image the trace-zero hyperplane. Thus the count is three times the number of zeros of the nondegenerate quadratic form \(\operatorname{Tr}(y^2)\) over \(\mathbb F_3\). Nondegeneracy follows from the trace pairing. Diagonalize it and use the two nontrivial additive characters. Each one-dimensional sum is \(\pm i\sqrt{3}\), since it equals \(1+2\exp(\pm 2\pi i/3)\). In even dimension the two products agree. The answer is

\[                              q\ \pm\ 2\sqrt q.\]

No rational function \(f\) of \(q\) has these values infinitely often: that would give \((f(q)-q)^2=4q\) identically, impossible by the order of vanishing at zero. Hence each of the three counts for this same fixed quiver agrees with any rational function at most finitely often along these field sizes. A finite list fails as well. Dividing \(C_J\) by \(|J|\) gives the conjugacy class count of \(1+J\) by orbit counting, so that count has the same obstruction.

Likewise \(C_{A^\times}/|A^\times|\) counts conjugacy classes under \(A^\times\) contained in \(1+J\). Here \(|A^\times|=|J|\prod_i|\mathrm{GL}_{d_i}(k)|\) for summand multiplicities \(d_i\). In characteristic \(p\) this normal subgroup \(1+J\) is intrinsic: it is the largest normal \(p\)-subgroup. A normal \(p\)-subgroup of a general linear group fixes a nonzero vector by orbit counting and hence the entire natural module by normality. Apply this to each factor of the quotient. Thus universal recovery holds also for this class count.

\section{Removing parallel arrows}\label{sec:2}

\begin{statementblock}{Theorem}{simple}{Simple quivers}

Some simple acyclic quiver of maximum undirected degree five and longest path five has radical count outside every finite list of rational functions on the fields \(q=3^{2h}\). Here the multiplicities can be large. Alternatively, one can keep multiplicities at most two and allow larger degrees. These are existence statements.

\end{statementblock}

Use the incidence construction for the curve directly, without extra frames or point copies. We describe a finite family of simple quivers from whose counts the answer follows by rational operations over \(\mathbb Q(q)\). First consider any simple bipartite interaction graph. Make one arm per vertex and give its center a single private edge to an opposite isolated vertex of multiplicity \(m\). This measures \(m\) times the dimension modulo \(\mathfrak m\) with \(\lambda=0\). Interpolate in \(q^m\), dividing first by the known dimension factors on every cut edge. Taking \(m\) from one through one more than the sum of the arm dimensions suffices. The minimum total, one per arm, selects precisely the cyclic modules. Alternatively use \(m\) distinct private scalar leaves per center. Divide out the arm factors and \(q^3\) per interaction. The result sums over all projective point and line labels with edge weight

\[ W=\mathbf J+(q-1)A_0,\]

where \(\mathbf J\) is all ones and \(A_0\) is the point-line incidence matrix.

Split each label into one copy per prescription and link consecutive copies by equality constraints. The new graph has degree at most three before adding arms and private tests. Realize equality links by even paths of length \(2r\) and point-line links by odd paths of length \(2r+1\), with fresh internal vertices and \(r\ge1\). Orient all interactions from the point side to the line side. Thus paths in the interaction graph do not increase the directed path bound.

Indeed, with \(n=q^2+q+1\) and \(P=\mathbf J/n\),

\[        WW^{\mathsf T}=\alpha P+\beta(I-P),\qquad
        \alpha=(n+(q-1)(q+1))^2,\quad \beta=q(q-1)^2 .\]

This follows from \(A_0A_0^{\mathsf T}=qI+\mathbf J\), and the same formula holds on the other side. After division by \(\alpha^r\), the even path gives \(P+z(I-P)\) and the odd one gives this matrix times \(W\), with \(z=(\beta/\alpha)^r\). For each of the three link kinds separately, a common length interpolates a polynomial of degree at most the number of links of that kind. The nodes are distinct for every \(q\). By homogeneity this permits every linear combination of the two matrices for that kind. In particular the even paths yield equality and the odd paths yield \(A_0\) or \(\mathbf J-A_0\). An isolated label, if present, simply contributes \(n\).

If every member of this finite family were covered by finitely many rational functions, so would be the curve count. This is impossible. In fact at least one member admits no such finite cover, even allowing a different choice at every field size.

\subsection{Keeping multiplicities and degrees small together}\label{keeping-multiplicities-and-degrees-small-together}

There is also a simultaneous version with multiplicities at most two, maximum degree seven and any prescribed minimum girth. Here is a local replacement for the private scalar leaves. Continue to divide out the known dimension powers of every cut edge. Write

\[      t(M)=\dim M/\mathfrak m M,\quad h(M)=\dim\mathfrak m M/\mathfrak m^2M .\]

At any arm vertex with associated suffix module \(M\), a single private edge will implement, by linear combinations, the factor

\[                         q^{3t(M)}(z-q^{h(M)-2t(M)})\]

for arbitrary rational \(z=z(q)\). As in the previous interpolation, all linear combinations are used to recover counts from a finite family.

At the other end attach a new arm \(1\to2\) in its reading order. As the two images have rank zero, one or two this arm is respectively \(k^3\), \(k\oplus L_a\) or \(R/\mathfrak m^2\). Here \(L_a\) is the two-dimensional cyclic module whose two images have projective direction \(a\). The extreme ranks give weights \(q^{3t}\) and \(q^{t+h}\). To interpolate their coefficients, hang two independent alternating paths of auxiliary arms \(1\to1\) from the new center. Such an auxiliary module is split \(k^2\) or one of the \(L_a\), with \(q-1\) assignments per direction. The transfer matrix, rows for the current type and columns summed over the next type, is

\[    \begin{pmatrix}q^4&(q^2-1)q^2\\ q^2&2q^2(q-1)\end{pmatrix}.\]

Indeed two nonsplit neighbors have tensor dimension one plus the indicator of equal directions. The matrix has distinct positive eigenvalues by positivity of the entries and determinant \(q^4(q-1)^2(2q+1)\). Its row sums differ, so applying its powers to the all-ones vector gives distinct projective ratios. Two lengths thus interpolate arbitrary coefficients on a split neighbor and a uniformly averaged nonsplit neighbor.

At the new arm, the ratio of the averaged nonsplit weight to the split weight for its three ranks is, respectively,

\[                    q^{-3},\quad 2/(q(q+1)),\quad 1 .\]

These follow by tensoring the three displayed modules with \(k^2\) and \(L_a\). They are distinct. The first path can therefore kill rank one. The second sets both remaining coefficients independently, compensating for the known split weights and the counts \(1\) and \((q^2-1)(q^2-q)\) of the two ranks. This proves the claimed factor.

For an original arm with tip dimension \(e=1,2\), first apply the factor to its middle-plus-tip suffix \(S\). There \(\mathfrak m^2 S=0\) and \(2t-h=3t-2-e\). Use one zero per possible \(t>2\) to force \(t(S)=2\), hence \(\mathfrak m S\) equals the tip. At the center let \(k_0\) be the dimension spanned in the middle by the first two images. If \(k_0=2\) the whole arm is cyclic and \(2t-h=0\). If \(k_0=0\) we get \(2t-h=6-e\). For \(k_0=1\) the second images span at most one dimension, since the first images are dependent modulo the tip and the operators commute. Thus \(2t-h\) is \(3-e\) or \(4-e\). Kill these three unwanted values \(j\) with \(z=q^{-j}\), leaving a known nonzero scalar on the cyclic arms.

Every center now has at most three interaction neighbors, one arm neighbor and three tests. Middle vertices have at most two tests. All new attachments are trees. Taking the initial interaction paths sufficiently long gives the asserted girth. This argument asserts existence and needs no efficiency in the number of interpolation queries.

\section{When every multiplicity is one}\label{sec:3}

\begin{statementblock}{Theorem}{scalar}{All multiplicities one}

Some simple acyclic quiver of longest path six, with every summand multiplicity one and at most one directed path between each pair of vertices, has radical count outside every finite list of rational functions on \(q=3^{2h}\). In particular this holds for a pattern group. The girth can be made larger than any prescribed constant.

\end{statementblock}

Here the projective plane survives but many of its lines disappear. We show that the surviving chords of a conic suffice for arithmetic. As before it is enough to recover one count outside every finite rational list from a fixed finite family, using rational operations in \(q\). All constructions below are independent of \(h\). We only need sufficiently large \(q\).

\subsection{A point and a chord}\label{a-point-and-a-chord}

Read the left arm from its center as a chain of four scalar spaces, reversing the arrows as before. Read the right arm as two chains of two arrows with just the initial center in common. Add interactions from left centers to right centers. The graph of interactions will be simple. There is a unique path whenever the endpoints are comparable. The cut formula applies since the paths on each side are unique.

Interpolate with distinct private scalar leaves as in the simple quiver argument. Select quotient dimension one modulo \(\mathfrak m=(x,y)\) at every center, and additionally dimension two for the three-dimensional suffix of each left arm. The second selection uses a separate number of leaves attached to the first vertex after the center in the reversed reading. Once the whole module is cyclic, its suffix is \(\mathfrak m H\) and the latter quotient dimension is at most two. Thus both selections use extremal totals. The left modules have successive dimensions \(1,2,1\) and are exactly \(H_W\) as above.

In the left suffix choose a two-space containing \(\mathfrak m^2H\), then a one-space inside it to complete the arm flag. The quadratic multiplication form on \(\mathfrak m H/\mathfrak m^2H\) takes values in the one-dimensional \(\mathfrak m^2H\). For a nonsingular form, each of the \(q+1\) two-spaces forces the last space to be \(\mathfrak m^2H\). For a rank-one form, one two-space is killed by both operators and permits any of its \(q+1\) lines. All other choices still force the last space. After a common factor, the weights are therefore \(q+1\) off the conic and \(2q+1\) on it. The common factor is the order of the full flag stabilizer divided by \((q-1)q^3\). In dual quadratic coordinates the conic is

\[                 C=\{[a^2:ab:b^2]:[a:b]\in\mathbb P^1(k)\}.\]

On each right branch let \((a,b)\) be the first arrow pair. Cyclicity forces the two first pairs independent. Commutation makes the second pair on each branch proportional to its first pair, with nonzero multiplier since both tips must be spanned. The actions of \(x^2,xy,y^2\) on the center therefore give rows proportional to \((a^2,ab,b^2)\). We obtain precisely the chords joining distinct points of \(C\). Each chord occurs \(2(q-1)^4q^4\) times, from ordering its endpoints, scaling both first pairs, choosing both multipliers and filling the two length-two path pairs.

\subsection{Recovering unweighted incidence}\label{recovering-unweighted-incidence}

Remove the common factors including \(q^3\) per interaction. The edge matrix is now \(W=\mathbf J+(q-1)A_0\) for incidence between all points and just the chords. We explain the interpolation carefully because \(W\) is rectangular.

There are \(m=q(q+1)/2\) chords. The chord degree \(d\) of a point is \(q\) on the conic and \((q-1)/2\) or \((q+1)/2\) off it. Indeed from an outside point the \(q+1\) conic points are paired by chords except for tangent contacts, of which there are two or none by the quadratic equation for contact. Attach \(j\) new chord leaves to a point, meaning new right arms each with one interaction. This multiplies its weight by

\[                    (m+(q-1)d)^j.\]

For the three types the bases are distinct. Interpolate independently with \(j=0,1,2\) at each point. Thus we can prescribe a type and remove its weight, or give all points weight one. This can use exponentially many quivers in the incidence diagram size. The diagram here is fixed.

Now \(W^{\mathsf T}W\) is a positive multiple of the identity plus a positive multiple of the all-ones matrix: each chord contains \(q+1\) points and two distinct chords have exactly one point in common. Replace one interaction by an odd path, with all internal point weights normalized to one. The resulting matrices \(W(W^{\mathsf T}W)^j\) for two consecutive lengths in \(j\) span \(W\) and \(W\mathbf J\). On any fixed point type the latter is a nonzero constant matrix, so we can realize plain incidence. Do this edge by edge after fixing the types of the original points, summing over types when needed. We can start with arbitrarily large \(j\) to raise the girth. All the private tests attach trees. Inequalities between point labels follow by inclusion-exclusion on identifications, dropping redundant incidences and conflicting types as appropriate.

\subsection{Squaring with chords}\label{squaring-with-chords}

Choose three distinct labelled conic points as \(0,1,\infty\). There are \((q+1)q(q-1)\) choices, all equivalent by the action of the projective linear group on the parameter line. In these coordinates the finite points are \([1:t:t^2]\) and infinity is \([0:0:1]\). For nonzero finite \(a,b,c,d\) with \(a\ne b\) and \(c\ne d\), the three chords

\[               (0,\infty),\quad (a,b),\qquad(c,d)\]

are concurrent exactly when \(ab=cd\). Indeed the second chord has equation \(Z-(a+b)Y+abX=0\) and meets \(Y=0\) at \([1:0:-ab]\). Each chord and the intersection are uniquely determined, even when the last two chords coincide.

A chord cannot use the same endpoint twice. To test \(b=a^2\) for \(a,b\ne0\) and \(b\ne1\), introduce nonzero \(t,u\) and impose

\[                    at=1\cdot u,\quad au=bt\]

by the two concurrency tests. If \(b=a^2\), the excluded values of \(t\) are exactly \(a,1/a,1,b\). These are distinct: \(a\ne\pm1\) and in characteristic three the only cube root of one is one. Thus there are exactly \(q-5\) extensions and otherwise none. Interchanging the frame labels zero and one performs the same test in the coordinate \(1-x\).

Choose \(x\ne0,1,\infty\). Require \(b=x^2\) with \(b\ne0,1,\infty\), also excluding \(x=-1\). Count square roots of \(x\), of \(1-x\) and of \(1-b\) by three further tests, the last two in the interchanged coordinate. Each test uses its own auxiliary labels. After dividing by the number of frames and \((q-5)^4\) we get, with \(\chi\) the quadratic character extended by zero,

\[  \sum_{x\ne0,\pm1}(1+\chi(x))(1+\chi(1-x))(1+\chi(1-x^2)).\]

Here \(x\) ranges over the field. On this domain the last factor can be replaced by \(1+\chi(1+x)\), because the middle factor vanishes unless \(\chi(1-x)=1\).

Sum the modified expression first over the full field. The linear character sums vanish. Each of the three pair sums is \(-1\) since \(-1\) is a square and the roots are distinct. Indeed for distinct \(a,b\) the ratio \((x-a)/(x-b)\) takes all values except one as \(x\) runs outside \(b\). The triple sum is the character sum of \(x^3-x\) since \(-1\) is a square, hence \(\pm2\sqrt q\) by the trace calculation. Each excluded input contributes four to the modified expression. The result is

\[                         q-15\ \pm\ 2\sqrt q .\]

This again defeats any finite rational list. The construction uses simple quivers with a unique directed path for every comparable pair. Their path bases are therefore precisely the strict incidence bases of the reachability orders. This proves the assertion also for the corresponding pattern groups.

\section{The equations between the two ends}\label{sec:4}

Let \(Q\) be a finite acyclic quiver with no path of length four. At vertex \(i\) put \(M_i=\mathbb F_q^{m_i}\), allowing zero. Use a pair of independent matrices \(X_a,Y_a:M_i\to M_j\) for every nonempty path \(a:i\to j\). Count solutions of

\[              \sum_{ba=c}(X_bY_a-Y_bX_a)=0\]

on every path \(c\), with both pieces nonempty and \(a\) traversed first. This gives exactly the radical count for the direct sum of the indecomposable projectives with multiplicities \(m_i\), up to taking the opposite algebra. Indeed paths form bases for the corresponding Hom spaces, multiplication concatenates paths, and the positive-length ideal is nilpotent with semisimple quotient the product of matrix algebras. Zero-multiplicity vertices may first be suppressed, taking as arrows all paths between retained vertices with no retained interior vertex. Only the resulting path bound matters.

\begin{statementblock}{Theorem}{short}{Paths of length at most three}

The count belongs to \(\mathbb Z[q]\), also separately at each choice of the ranks \(a_u,b_v\) defined below. Consequently the number of conjugacy classes of one plus the radical is in \(\mathbb Z[q]\) without rank restrictions. In the unrestricted equations one may even replace the skew pairing at each intermediate vertex by any nonsingular two by two bilinear form, independently, without changing the count.

\end{statementblock}

Partition nonsources that are not sinks into \(U,V\) so all arrows among these internal vertices go from \(U\) to \(V\). Indeed two consecutive internal arrows would extend to a path of length four. Put isolated internal vertices in \(U\). For \(u\in U\) combine all source arrows \(e\) entering it, with one copy of the source space per arrow in \(D_u\). Similarly combine all sink arrows \(g\) leaving \(v\in V\) with one copy per arrow in \(E_v\). Define

\[   A_u=\binom{Y_e}{-X_e}_{e}:D_u\longrightarrow M_u^2,\qquad
   B_v=(-Y_g,\ X_g)_{g}:M_v^2\longrightarrow E_v .\]

These are arbitrary independent maps, with ranks \(a_u,b_v\). In the bilinear variant the matrix applied to the incoming pair at \(u\) or to the outgoing pair at \(v\) changes by an invertible transformation. Every split at \(u\) has just that first arrow on its incoming side and every split at \(v\) just that last arrow on its outgoing side. This proves the asserted invariance.

For an internal arrow \(f:u\to v\) write \(F=X_f,G=Y_f\). The length-two tests say exactly

\[       [F,G]A_u=0,\quad B_v\binom FG=0 .\]

Define two representations of the two-arrow quiver

\[ P_u=(M_u\rightrightarrows M_u^2/\operatorname{im} A_u),
 \qquad
 R_v=(\ker B_v\rightrightarrows M_v)\]

by the two inclusions followed by quotient and the two restricted projections. A morphism \(P_u\to R_v\) consists precisely of the column \((F,G)\) landing in the kernel and the induced map \([F,G]\) on the quotient. Hence the contribution is \(q^{\dim\operatorname{Hom}(P_u,R_v)}\).

All length-three tests with middle arrow \(f\) are \textbf{one} equation

\[                    B_v Z + W A_u=0 ,\]

where \(Z:D_u\to M_v^2\) stacks the pairs for \(fe\) and \(W:M_u^2\to E_v\) stacks those for \(gf\). No such variable occurs for a second middle arrow. The two images consist of maps into \(\operatorname{im}B_v\) and maps vanishing on \(\ker A_u\), intersecting in dimension \(a_u b_v\). Thus the exponent of \(q\) for these variables is

\[       (2m_v-b_v)\dim D_u+(2m_u-a_u)\dim E_v+a_u b_v .\]

A direct \(u\to j\) to a sink contributes exponent \((2m_u-a_u)m_j\). An arrow \(i\to v\) from a source contributes \(m_i(2m_v-b_v)\). Every remaining unassigned path pair is free and contributes \(2m_i m_j\) for endpoints \(i,j\). This accounts for all variables, including direct source-to-sink arrows and length-three paths.

\section{Summing the pencils}\label{sec:5}

At fixed ranks choose the images of \(A\) and the kernels of \(B\). Per choice multiply by the numbers of surjections onto the image and injections out of the quotient. These are products \(\prod_{i=0}^{r-1}(q^l-q^i)\) for rank \(r\) and ambient dimension \(l\) on the unconstrained side.

For \(P_u\) sum all isomorphism types of dimensions \((m_u,2m_u-a_u)\) whose two arrows jointly span the target. Weight each by \(|\mathrm{GL}_{m_u}(q)|/|\operatorname{Aut}P_u|\). This is exactly the number of images giving that type. Count the orbit under both basis changes, then divide by the choices of quotient basis. Dually sum \(R_v\) of dimensions \((2m_v-b_v,m_v)\) with joint kernel zero and weight \(|\mathrm{GL}_{m_v}(q)|/|\operatorname{Aut}R_v|\). Inside this \textbf{joint} sum multiply the Hom factors over internal arrows with repetition. The restrictions omit just a simple target summand for \(P\) and a simple source summand for \(R\).

We detail why the resulting rational expression is an integer polynomial. Use the classical Kronecker classification, as in \href{https://arxiv.org/pdf/math/0703178\#page=3}{Hubery, Section 1}. The directed blocks are sums of copies of indecomposables of dimensions \((j,j+1)\) and \((j+1,j)\), \(j\ge0\). The regular blocks are indexed by closed points of the projective line. At a point of degree \(e\) each vertex of the internal graph carries a partition \(\lambda\) of string lengths, contributing dimensions \((e|\lambda|,e|\lambda|)\). Between different points both Hom spaces vanish. At the same point the Hom dimension is \(e H(\lambda,\mu)\) where

\[                    H(\lambda,\mu)=\sum_{i,j}\min(\lambda_i,\mu_j).\]

Order the first directed family by increasing \(j\), then all regulars, then the other family by decreasing \(j\). Between distinct ordered blocks backward Hom vanishes and forward Hom equals the Euler pairing \(xx'+yy'-2xy'\) on dimensions \((x,y),(x',y')\). These rules also follow from the shift inclusions and projections for the directed strings. In particular every cross factor with a directed block only needs the aggregate dimension per regular part.

For any direct sum the automorphism count is \(q^{\dim\operatorname{End}}\) times \(\prod_T\prod_{i=1}^{m_T}(1-q^{-e_T i})\), over indecomposable types of multiplicity \(m_T\) and residue degree \(e_T\) (one on directed blocks). Indeed the semisimple quotient of its endomorphism ring is the product of those matrix algebras and invertibility is detected there.

Introduce one variable \(x_i\) per internal vertex to track regular dimensions on one shore. At a single rational point take the sum \(F(q,x)\) over tuples of partitions, weighting by the internal Hom factors, dividing by the regular automorphism counts and marking each size \(|\lambda_i|\) by \(x_i\). The whole regular contribution before interaction with directed blocks is

\[                 \prod_{e\ge1} F(q^e,x^e)^{c_e(q)},\]

where \(c_e\) counts degree-\(e\) points on the projective line. Here \(\sum_{e\mid j}e c_e(q)=q^j+1\) by counting its points over extensions. In bounded dimensions the product truncates, giving a rational function of \(q\) by binomial expansion.

Its Laurent expansion at infinity has integer coefficients. Indeed factor \(F\) formally into factors \((1-q^i x^\alpha)^{-b}\) with integer \(b\), \(\alpha\ne0\), by removing one total \(x\) degree at a time. For each monomial its coefficient is an integral Laurent series in \(q^{-1}\) with exponents of \(q\) bounded above. Use each integer coefficient as a factor multiplicity, allowing either sign. Only finitely many terms enter any specified \(x\) degree and Laurent coefficient. Under the displayed product each factor becomes

\[          (1-q^i x^\alpha)^{-b}(1-q^{i+1}x^\alpha)^{-b}\]

by taking formal logarithms and using the divisor identity. All remaining factors also have integral Laurent expansions. Thus so does the answer.

A rational function integral in value on all prime powers is a polynomial over the rationals. After division its proper remainder tends to zero and its polynomial part has bounded denominator on integers, forcing the remainder eventually to vanish. The Laurent argument now gives integer coefficients. For the class count divide by the group size, a power of \(q\), and apply the same argument. Indeed two elements \(1+X,1+Y\) commute precisely when \(X,Y\) do.

\subsection{Computing the polynomial}\label{computing-the-polynomial}

For a fixed quiver the degrees are bounded by twice the dimension of the radical, polynomial in the unary input. Interpolate at that many plus one successive powers of two. At each evaluation process directed types together across all internal vertices, retaining accumulated dimension vectors. Add each cross Hom exponent in the permitted direction by the Euler formula. Within a regular point process string lengths in descending order, choosing multiplicities simultaneously. The cross term with earlier strings uses only their number per vertex since the minimum is the new length. Accumulate sizes and numbers, then power the point series by binary powering through the required degrees. The number of counters is fixed. With total multiplicity \(B\), denominators divide a power \(q^{O_Q(B^2)}\) times \(\prod_{j=1}^{2B}(q^j-1)^{O_Q(B)}\) by the unit fractions. Numerators have polynomial bit sizes since at most \(O_Q(B)\) strings contribute per term and the number of available parameters through degree \(2B\) is \(q^{O_Q(B+1)}\). Truncation keeps only nonnegative contributions at numerical evaluations. Exact interpolation therefore takes polynomial bit time.

\subsection{A branching check and the next obstruction}\label{a-branching-check-and-the-next-obstruction}

Take a four-vertex chain with \(l\) parallel middle arrows, all multiplicities one. Classify the two endpoint pairs as both zero, one zero, nonzero proportional or independent. The formula gives

\[ q^{2l}\left(q^{6l}+(q^2-1)(q+1)q^{4l}
                   +(q^2-1)(q^2-q)q^{3l}\right).\]

For \(q=2,l=2\) literal enumeration of the \(2^{16}\) assignments on paths of lengths one and two, testing every split equation and multiplying by \(16\) for the free length-three assignments, gives \(108544\). At length four the middle split also multiplies two unknown length-two matrices. Independence by middle arrow has then been lost. No reduction of that term to the displayed Hom product is assumed.

\section{A cut through the middle of a path of length four}\label{sec:6}

\begin{statementblock}{Theorem}{four}{Paths of length at most four}

The commuting-pair and conjugacy-class polynomials in \(\mathbb Z[q]\) exist also for every quiver with paths of length at most four and arbitrary multiplicities. Here we use the original commutator. For fixed quiver the bit cost of computing all coefficients is \(\exp(O_Q(B/\log(B+2)))\) up to polynomial factors in total multiplicity \(B\).

\end{statementblock}

\begin{namedproof}{Theorem}{four}{Proof}

The proof works by first eliminating a vertex of \textbf{any} acyclic quiver. The price is a rank distribution on two representations. At length four both have all twofold products zero. Two applications of finite Fourier summation then reduce the needed distribution to ordinary Hall numbers of matrix pencils.

\subsection{Eliminating a vertex}\label{eliminating-a-vertex}

Fix a vertex \(w\) with space \(M\) of dimension \(m\), and fix a commuting pair on all paths avoiding \(w\). Form

\[ I=\bigoplus_{a:i\to w}M_i,\quad J=\bigoplus_{b:w\to j}M_j\]

over nonempty paths. On \(I\) let \(X_I\) act by stripping each possible nonempty initial segment off an incoming path, applying its \(X\) matrix and retaining a nonempty path. On \(J\) let \(X_J\) append each possible nonempty segment using its matrix. Define \(Y\) likewise. Both pairs commute by the equations on the removed or appended segments.

Write \(F_X,F_Y:I\to M\) and \(G_X,G_Y:M\to J\) for the paths ending and starting at \(w\). Every path through \(w\) in its interior splits uniquely there. Its two variables therefore belong to arbitrary matrices \(C_X,C_Y:I\to J\). The remaining equations are

\[ \begin{split}
 F_XY_I-F_YX_I&=0,\quad X_JG_Y-Y_JG_X=0,\\
 X_J C_Y-Y_J C_X+C_X Y_I-C_Y X_I+G_X F_Y-G_Y F_X&=0 .
 \end{split}\]

Each split is before, after or at \(w\), so no product is omitted.

For any space \(A\) with a commuting pair set

\[ Z(A)=\{(x,y):X_A y=Y_A x\},\quad B(A)=\{(X_A z,Y_A z):z\in A\},
 \quad H(A)=Z(A)/B(A).\]

Write \(i=\dim I,j=\dim J\). The number of extensions equals

\[ q^{ij+m(2i-\dim B(I)+\dim Z(J))}
 \sum_{D:J\to I\ \mathrm{intertwining}}
             q^{-m\operatorname{rank} H(D)} .                 \tag{1}\]

Indeed impose the last matrix equation by additive characters with the trace pairing against \(D\), dividing by \(q^{ij}\). Summing both \(C\) matrices gives \(q^{2ij}\) exactly for intertwiners of both operators and zero otherwise. Each column of the \(G\) pair is a cycle in \(Z(J)\). Each row of the \(F\) pair ranges over the annihilator of \(B(I)\) under \((f,g),(x,y)\mapsto fy-gx\). Indeed on \((D G_X,D G_Y)\) this gives the negative of the corresponding contribution to the trace of \(D(G_XF_Y-G_YF_X)\). Its character sum therefore enforces that the corresponding cycle maps into \(B(I)\). There are \(q^{\dim Z(J)-\operatorname{rank}H(D)}\) such cycles per column, proving (1). Equivalently this pairing computes the action on first Koszul homology.

\subsection{The rank law for pairs with zero products}\label{the-rank-law-for-pairs-with-zero-products}

Suppose all products of two operators vanish on each side. For either module take \(T\) the common kernel and split off a complement \(S\). The maps are now a pencil \(A=(X,Y:S\to T)\). Every intertwiner consists of a pencil morphism \(\phi:J\to I\) on the two grades together with a completely free \(C:S_J\to T_I\), because common kernels are preserved.

For any pencil \(A\) put

\[ U_A=\ker[-Y,X]\subseteq S_A^2,\qquad
 V_A=T_A^2/\operatorname{im}\binom XY.\]

Then \(H(A)=U_A\oplus V_A\) for our split modules. On these spaces the induced map is block lower triangular with diagonal maps induced by \(\phi\) and lower left block induced by \(C\oplus C\). Write \(K=\ker\phi,L=\operatorname{coker}\phi\) as pencils. The first diagonal kernel is \(U_K\), the second diagonal cokernel is \(V_L\), directly by restriction and quotient. Hence

\[ \operatorname{rank}H(D)=
 (\dim U_J-\dim U_K)+(\dim V_I-\dim V_L)
 +\operatorname{rank}\left(U_K\xrightarrow{C'\oplus C'}V_L\right),\]

where the last arrow includes restriction and projection. Indeed project the image to its first component, then quotient its vertical kernel by the second diagonal image. The map \(C':S_K\to T_L\) is arbitrary with constant multiplicity \(q^{\dim S_J\dim T_I-\dim S_K\dim T_L}\).

\textbf{The second Fourier sum.} Let \(\mathcal S\) be the linear space of these last arrows, from a space of dimension \(u\) to one of dimension \(v\). The average of \(q^{-m\operatorname{rank} A}\) on \(\mathcal S\) depends only on the rank counts of its trace annihilator. In detail it is

\[ q^{-mu}\sum_{D'\in\mathcal S^\perp}
       \sum_{\substack{x:\mathbb F_q^m\to\mathbb F_q^u\\
                        \operatorname{im}D'\subseteq\operatorname{im}x}}
                           q^{-v\operatorname{rank} x}.\]

Expand \(q^{-m\operatorname{rank} A}\) by counting \(x\) with \(Ax=0\), divided by \(q^{mu}\). Expand the normalized indicator of \(\mathcal S\) by the characters of its annihilator. On the maps killing \(\operatorname{im}x\) the character is trivial precisely under the displayed containment. For rank \(d'\) of \(D'\) and \(l\) of \(x\), the inner multiplicity is the number of \((l-d')\)-subspaces of dimension \(u-d'\) ambient space times the number of surjections from dimension \(m\) to \(l\), with impossible dimensions omitted.

Here the dual space is itself controlled by \textbf{one ordinary pencil morphism}. Write \(p_1,p_2:U_K\to S_K\) for projections and \(i_1,i_2:T_L\to V_L\) for the coordinate inclusions followed by quotient. Orthogonality says

\[                   p_1 D'i_1+p_2D'i_2=0 .\]

Define shifts on pencils by

\[ R(A)=(U_A\rightrightarrows S_A;\ p_1,p_2),\qquad
 L'(A)=(T_A\rightrightarrows V_A;\ i_2,-i_1).\]

Then \(D':V_L\to U_K\) is the target component of a unique morphism

\[                          L'(L)\longrightarrow R(R(K)).\]

Its source component has coordinates \((D'i_2,-D'i_1)\), which belong to \(\ker[-p_2,p_1]\) exactly by orthogonality. Hence we need only the dimension of the image at one vertex of an ordinary morphism.

These shifts create no new field parameters. On a regular block \((1,A)\) the first kernel is the graph of \(A\), and in the second quotient \(-i_1=i_2 A\). Both shifts preserve the block. The infinity form \((A,1)\) works by using the other coordinate. On the directed strings with successive coordinate inclusions or projections the shifts move one place along the corresponding family, killing the terminal simple when appropriate. Explicitly \(R\) sends the inclusion block \((j,j+1)\) to \((j-1,j)\) for \(j>0\) and kills \((0,1)\), and sends the projection block \((j+1,j)\) to \((j+2,j+1)\). The equation \(Xy=Yx\) gives the first statement by deleting the two outside coordinates and the second by overlapping the two lists in \(j\) positions. The dual quotient gives the reverse rules for \(L'\).

\subsection{Computing individual Hall numbers with shared parameters}\label{computing-individual-hall-numbers-with-shared-parameters}

For a pencil map \(J\to I\) with kernel \(K\), image \(B\) and cokernel \(L\), the count is

\[                F^J_{B,K}\,|\operatorname{Aut}B|\, F^I_{L,B},\]

where \(F^A_{B,K}\) counts subrepresentations of type \(K\) with quotient of type \(B\). Choose the kernel and image and identify the resulting copies of \(B\). The same formula counts the shifted morphisms, summing over all types with the prescribed image dimension at the target. Thus we need Hall numbers with \textbf{shared} point parameters. Separately averaging the two factors over points could lose their correlation.

For mere existence one can apply \href{https://arxiv.org/pdf/1512.03504\#page=25}{Deng and Ruan, Definition 6.1 and Theorem 6.6} to the two-arrow quiver. Their individual polynomials work uniformly on distinct closed points with specified degrees and common labels, for sufficiently large fields. We give an effective argument for every field, adapting \href{https://arxiv.org/pdf/math/0703178\#page=6}{Hubery, Sections 2-4}. The purpose is the complexity bound and control of simultaneous parameters, with no need to construct the polynomials in that theorem.

Write \(a_C=|\operatorname{Aut} C|\). Use Hall multiplication \([B][K]=\sum_A F^A_{B,K}[A]\). It is associative by counting two-step flags. The \href{https://arxiv.org/pdf/math/0703178\#page=6}{Riedtmann and Green formulas} in these conventions are

\[ \sum_E F^E_{B,K}/a_E=q^{-\langle B,K\rangle}/(a_B a_K),
 \quad
 F^{X\oplus Y}_{X,Y}=\frac{a_{X\oplus Y}}{a_Xa_Y|\operatorname{Hom}(X,Y)|},\]

\[ \sum_E\frac{F^E_{B,K}F^E_{X,Y}}{a_E}
 =
 \sum_{A,C,D,H}
 q^{-\langle A,H\rangle}
 F^B_{A,C} F^K_{D,H} F^X_{A,D} F^Y_{C,H}
 \frac{a_Aa_Ca_Da_H}{a_Ba_Ka_Xa_Y}.
 \tag{2}\]

Here the Euler form uses the dimension vectors. The second identity uses that any exact sequence with middle \(X\oplus Y\) and ends \(X,Y\) splits, by applying \(\operatorname{Hom}(X,-)\) and comparing dimensions. The same argument gives \(\dim\operatorname{End}(E)<\dim\operatorname{End}(X\oplus Y)\) for every nonsplit extension. Indeed \(\dim\operatorname{Hom}(X,E)\) strictly decreases, \(\dim\operatorname{Hom}(Y,E)\) cannot increase and \(\dim\operatorname{End}(E)\) is bounded by their sum.

We compute in increasing total dimension of the middle, with zero end cases immediate. For a fixed total dimension first treat regular indecomposable middles, then decomposable middles in increasing endomorphism dimension, then directed indecomposable middles.

\begin{itemize}
\tightlist
\item
  For a decomposable middle \(X\oplus Y\), take the first indecomposable in the order of the pencil sum for \(X\), with \(Y\) the rest. Unless this splits a regular point, \(\operatorname{Ext}^1(X,Y)=0\) and (2) has just one middle on the left. If the first regular point has multiple summands, keep all of that point together whenever there is another block after it. Thus the only necessary split through a point is for a middle supported on that point alone. Every extension then stays in that tube. The other terms on the left have smaller endomorphism dimension and are known, including their two Hall factors. The right side uses only smaller middles. Divide by the known nonzero split coefficient.
\item
  For a directed indecomposable middle use the first formula and subtract all decomposable contributions. No other indecomposable has that dimension vector.
\end{itemize}

It remains to justify the initial step of this order. Let the middle \(A\) be a regular indecomposable of length \(t\) at degree \(d\). The kernel \(K\) has no preinjective summand, and the quotient \(B\) has no preprojective summand, by Hom vanishing. If \(K\) is regular, so is \(B\) by the difference of its two dimensions. In that case the tube is uniserial on \(A\), giving exactly one choice for each allowed pair of submodule and quotient lengths, zero otherwise.

If \(K=P\oplus K'\) with \(P\) the first preprojective summand and \(K'\ne0\), then \([P][K']=c[K]\) with known split coefficient. Compute

\[    c F^A_{B,K}=\sum_C F^C_{B,P} F^A_{C,K'}\]

by induction on the kernel size within this same middle. This leaves \(K=P\) indecomposable of dimensions \((a,a+1)\). Now \(B\) has one preinjective \(I\) and possibly a regular part \(R\). If \(R\ne0\), expand \(([R][I])[P]=[R]([I][P])\). The left product \([R][I]\) is split. On the right a quotient \(R\) of \(A\) has regular kernel, already treated, and the remaining Hall number has smaller middle.

Finally take \(B=I\). Then

\[                  F^A_{I,P}=(q^{dt}-q^{d(t-1)})/(q-1)\]

for compatible dimensions. To see this write \(A=(1,z)\) on \(k[z]/f^t\) for the irreducible \(f\) of degree \(d\), interchanging arrows at infinity. A morphism from the inclusion string \(P\) is specified by the first vector \(v\) in the target of the pencil, with successive vectors \(zv,\ldots,z^a v\). A cyclic vector gives an injection since \(a<dt\). A noncyclic vector leaves a nonzero regular quotient, by projecting both spaces onto the quotient by the cyclic span. Conversely a regular summand in the cokernel would give a nonzero regular quotient of \(A\) killing \(v\), impossible for a cyclic vector. The cokernel is therefore the required single preinjective precisely in the cyclic case among injections. Count generators and divide by \(a_P=q-1\).

Every sum in this recursion uses only a bounded number of jointly typed pencils at a time. A joint type records directed multiplicities, then, for each degree, a multiset of tuples of partitions, one tuple per occupied point. This specifies all coincidences. Given fixed outer types, refine each previously occupied slot of a given tuple type into new tuple types in the required multiplicities, with its multinomial coefficient. For fresh slots use the falling factorial of the remaining point count \(c_d(q)\) after subtracting previously occupied slots, divided by the factorials of identical new tuple multiplicities. This counts assignments to actual points with the outside parameters held fixed. Terms with insufficient points are omitted. For large fields each coefficient is rational in \(q\) by the divisor formula for \(c_d\), and at every finite field all feasible joint types can be processed numerically. This proves the claimed parameter control by induction.

\subsection{Assembling all vertices}\label{assembling-all-vertices}

Take as centers all vertices with at least two arrows of path length on each side. No path visits two centers, since that would require length at least five. Deleting them leaves the previous length-three problem. Keep its boundary partition from the original graph. Every other internal vertex has incoming depth one (put it in \(U\)) or outgoing depth one (put it in \(V\)). A vertex in \(U\) can only receive source arrows, a vertex in \(V\) can only send to sinks. A vertex that loses all arrows on one side after deletion keeps its assigned role, with the same formulas.

For each center the incoming and outgoing paths have length at most two. Thus all products vanish on each of \(I,J\). More precisely \(I\) is a direct sum, one copy of the two maps on \(D_u\to M_u\) for every arrow \(u\to w\), plus trivial summands for direct source arrows. Similarly \(J\) uses the maps \(M_v\to E_v\) once per arrow \(w\to v\) and trivial summands for direct sink arrows. To put such a pencil in the common-kernel convention move its joint source kernel into the target with zero arrows. This replaces a simple summand by the opposite simple.

Consequently all center factors use just the \textbf{same} boundary pencils as the length-three calculation. In fact, writing the entering pair as \((X,Y)\), \(P_u\) is \(L'(X,Y)\) up to a common change of target coordinates, and \(R_v=R(X,Y)\) on the outgoing side. For the first assertion the coordinate rotation \((x,y)\mapsto(y,-x)\) maps the image of \((X,Y)\) onto that of \((Y,-X)\) and sends \((i_2,-i_1)\) to the two standard inclusions in the rotated quotient. Thus one may sum directly over isomorphism types of the original entering and outgoing pairs with ordinary orbit sizes \(|\mathrm{GL}_s||\mathrm{GL}_t|/|\operatorname{Aut}|\) for their dimensions \(s,t\). Their ranks \(a_u,b_v\) follow from the joint kernel and span. Given the boundary data, factors (1) for different centers are independent. This proves a single rational function counts all solutions for sufficiently large prime powers.

\subsection{From large fields to every field}\label{from-large-fields-to-every-field}

As before, integrality of values gives a polynomial \(P(q)=\sum c_i q^i\) over the rationals for sufficiently large \(q\). For any fixed prime \(p\) the commuting equations define an affine variety over \(\mathbb F_p\). Its point counts \(N_r\) over degree \(r\) extensions agree with \(P(p^r)\) for all sufficiently large \(r\). By \href{https://websites.umich.edu/~mmustata/zeta_book.pdf\#page=108}{Dwork rationality} the series \(\exp(\sum_{r\ge1}N_r z^r/r)\) is rational. Its logarithmic derivative is

\[         \sum_i \frac{c_i p^i}{1-p^i z}
            + \sum_{r\ge1}(N_r-P(p^r))z^{r-1}.\]

The last sum is a polynomial. A rational function\textquotesingle s logarithmic derivative vanishes at infinity and has integer residues. Thus that polynomial is zero and every \(c_i\) is integral. This works for each \(p\). Division by the radical group size gives the class count as before.

\subsection{Cost and shared boundaries}\label{cost-and-shared-boundaries}

For a fixed quiver and unary total multiplicity \(B\) both polynomials at length four can be computed in

\[                   \exp(O_Q(B/\log(B+2)))\]

bit operations up to polynomial factors. More generally, take positive multiplicities and supply a tree decomposition of width \(k\) of the undirected graph on the internal vertices, ignoring parallel copies. Write \(L\) for one plus the largest of the dimensions

\[     \dim D_u+m_u,\quad \dim E_v+m_v,\qquad
     \dim I_w+\dim J_w+m_w\]

over boundary vertices and centers. The bound becomes \(\exp(O_k(L/\log(L+2)))\) times a polynomial in the explicit input size and \(B\). In particular bounded width and bounded local dimensions suffice for polynomial time.

To count the states, a bounded number of jointly marked pencils of total size \(n=O_k(L)\) has \(\exp(O_k(\sqrt n))\) choices of directed multiplicities by the partition bound. An occupied point of weight \(s\) has \(\exp(O_k(\sqrt s))\) possible marks, including the choice of degree dividing \(s\) and a bounded tuple of partitions. Their multisets have generating function bounded coefficientwise by \(\prod_{s\ge1}(1-z^s)^{-b_s}\) with \(b_s=\lceil \exp(C_k\sqrt s)\rceil\). At \(z=e^{-t}\) the log of this product is at most

\[ (1-e^{-t})^{-1}\sum_{s\ge1} b_s e^{-ts}\le \exp(O_k(1/t))\]

for \(0<t\le1\), by \(C_k\sqrt{s}\le ts/2+C_k^2/(2t)\). Take \(t\) a sufficiently large constant divided by \(\log(n+2)\) and multiply the product by \(e^{tn}\) to bound the coefficient. Enumerate sorted multisets through this weight, testing the degree capacities as one goes. Every partial multiset is itself in the bound. The Hall recursion needs only tables on triples and sums over bounded tuples of pencils within a constant multiple of the original dimensions, including the two shifts. Thus tabulating all needed center factors stays within this bound.

For a numerical evaluation at a fixed field the exponential factor improves to \(\exp(O_{k,q}(L/\log^2(L+2)))\). Indeed for \(L\) large put \(D=\log_q L\). At degrees below \(D/2\) there are \(O_q(\sqrt L)\) slots, so distributing sizes and choosing their bounded tuples of partitions costs \(O_k(\sqrt L\log L+L^{3/4})\) bits by Cauchy-Schwarz. For the remaining degrees use weight \(\lceil s/D\rceil\), totaling \(O_k(L/D)\). At new weight \(j\) there are at most \(Dj\) degrees and total local length at most \(2j\). Thus in the product estimate above the mark bound increases only by an \(O(D)\) factor after adjusting the square-root constant. The result follows with the same choice of \(t\). This second logarithm need not survive interpolation over growing fields.

For clarity, store at each bag the sum for a \textbf{fixed} assignment of its point labels, indexed only by their joint type. At a boundary vertex store its pencil. At a center store the partial incoming and outgoing direct sums contributed by edges already processed. Introduce a center with zero sums. Process each internal edge once while both ends are present, adding its repeated summands to a center or charging the ordinary boundary edge factor. At a join keep boundary pencils equal and add partial center sums. Add direct exterior summands and charge (1) once on forgetting the center. Charge boundary orbit sizes and exterior factors once on forgetting each boundary vertex. Free global factors can be charged separately. These operations are available by splitting bags into single-vertex changes, binary joins and edge steps. The bags containing each vertex are connected, so forgetting it occurs only after all its incident edges have been included.

At each transition enumerate the joint types of all participating bags. Multiply each compatible term by the number of extensions of the fixed output labels, using the slot rule above. This counts even assignments where the two input sums share parameters. Once these bag assignments are fixed, choices internal to the two child subtrees are independent. Coincidences among forgotten parameters need no further weights. Induction from the leaves gives the desired scalar at the empty root.

Evaluate at successive powers of two as at length three. There are polynomially many paths and the degree is at most twice the radical dimension by the trivial solution bound. All intermediate lengths are polynomial in the explicit input and \(B\). Indeed point counts through degree \(O_k(L)\) have \(O_k(L\log q)\) bits. Each completed Hall count is a subspace count bounded by \(q^{O_k(L^2)}\) up to polynomial factors in \(L\). Within one Hall step all denominators divide products of powers of \(q\) and of \(q^i-1\) for \(i=O_k(L)\) with polynomial multiplicities by the automorphism formula. Division by a split coefficient occurs only at the end of that step, yielding an integer. The same denominator control applies to the Gaussian formulas. Completed center factors and orbit sizes are integers. Bag totals are bounded by the number of assignments of all path matrices times the number of assignments of auxiliary types, both of polynomial bit length. Exact rational operations with reduction and the final interpolation therefore cost polynomial overhead.\end{namedproof}

\textbf{Independent calculation of the cut, not a verification of the Hall reduction.} On the five-vertex chain with multiplicities one and \(r,s\) parallel arrows immediately before and after its center, use the binary field. For \((r,s)=(1,1),(2,1),(1,2)\) the numbers of commuting pairs were \(62464,50200576,50200576\). Enumerate all \(X\) on nonempty paths and add \(2^{\#\text{paths}-\operatorname{rank}[X,-]}\), constructing the linear equations by every split of each path. Separately loop over the four assignments on each exterior arrow, enumerate all linear maps \(D\) between the resulting spaces of dimensions \(2s,2r\), keep intertwiners and evaluate (1) by taking the rank of the projected cycles modulo the boundary image. The two methods agreed.

\textbf{Check of the second Fourier sum.} Over the binary field take \(K,L\) of dimensions \((2,2)\). Independently put each first arrow in rank normal form of rank zero, one or two and vary both second arrows freely. For each of the \(48^2\) pairs, enumerate the sixteen maps \(C'\) and take the rank on \(U_K\) modulo the image defining \(V_L\). For the dual calculation enumerate four columns in \(U_K\) that kill the image defining \(V_L\) and satisfy \(p_1 D'i_1+p_2 D'i_2=0\). Substitution of their ranks in the inner multiplicity formula agreed with the direct average for both \(m=1,2\) in every case. This covers every pair of those dimensions by independent basis changes. It does not test the field-uniform Hall theorem.

\textbf{Limit.} The cut formula (1) itself has no length restriction. At length five two adjacent middle vertices can occur. After eliminating one, an incident module can have nonzero products of length two. The decomposition into a single pencil morphism and a free block then needs a replacement.

\section{Why scalar arms need a sixth step}\label{sec:7}

\begin{statementblock}{Theorem}{scalarbound}{The scalar threshold}

With multiplicities one, all three counts are integer polynomials for paths of length at most five. At length six they can fail even to admit finite rational lists.

\end{statementblock}

Cut after incoming depth two. The left side consists of the vertices with longest entering path of length at most two. Remaining vertices have outgoing depth at most two. Read the left side backwards and transpose. At a vertex form the module on all paths starting there on its side, with an endpoint space for each path including the empty path. An operator sends each path to its extensions by the corresponding path blocks. A crossing path specifies one crossing arrow and two tails. Thus the same rectangular matrix equation applies even with several paths between two vertices.

Set \(R=k[x,y]\), \(\mathfrak m=(x,y)\). A module with \(\mathfrak m^2M=0\) is described by a pencil, using the two maps from \(M/\mathfrak m M\) to \(\mathfrak m M\). Simple summands may be kept separately. Write \(F=R/\mathfrak m^2\), and \(L_a\) for the two-dimensional cyclic module with image direction \(a\in\mathbb P^1(k)\).

\subsection{Classifying one new generator}\label{classifying-one-new-generator}

For radical pairs, first fix all maps at vertices of outgoing depth one in reading order. Their modules are sums of simples with at most one \(L_a\) or one \(F\), according to the rank of the two images of the initial vector. The weights are ordinary rank counts, uniform for each direction. A depth-zero endpoint contributes only a simple. For a depth-two vertex its nonempty paths form a suffix \(S\), one copy of the corresponding module per first arrow. There is one new generator \(e\). Its images \(xe,ye\) in \(S\) are arbitrary subject to \(xye=yxe\). Choices for different depth-two vertices are independent conditional on the depth-one data, since each length-two path starts at just one of them.

Modulo \(\mathfrak m S\) these images are arbitrary on the simple summands, proportional as a pair to the direction on each \(L_a\), and zero on every \(F\) by commutation. Their radical components are unrestricted. Let \(p\) be their rank modulo \(\mathfrak m S\), and \(D\) the directions with nonzero components in the \(L_a\)\textquotesingle s. A basis change among copies leaves one active copy per such direction. Maps from those copies to simples remove the simple coordinates in their span. The counts use only dimensions and ranks: choose a nonzero vector in each active multiplicity space and a pair on the simple part with prescribed rank after projection away from the active span.

If \(p=0\) remove unused simples. For the remaining suffix pencil \(P\) we append an arbitrary column to each matrix. The number giving pencil \(T\) is

\[       q^{\dim P_{\rm source}} F^T_{\sigma,P}
           |\operatorname{Aut}P|\,|\operatorname{Aut}\sigma|/
           |\operatorname{Aut}T| ,\]

where \(\sigma\) is the simple source. Indeed choose the subobject and identify both ends, choose a lift of its quotient basis, then divide by the automorphisms of \(T\).

For \(p=2\) absorb both radical parts by changing lifts of a basis of \(S/\mathfrak mS\). Besides unchanged summands we obtain \(F\) if \(D\) is empty. For a singleton \(a\) take coordinates with \(a=(1,0)\). We obtain \(G_a=R/(\mathfrak m^3,xy,y^2)\). For \(d=|D|\ge2\) we obtain \(B_D\) on \(e,u_i,v_i\) with

\[           (x,y)e=\sum_{i\in D} c_i u_i,\qquad
           (x,y)u_i=c_i v_i,\quad \mathfrak m v_i=0 ,\]

with \(c_i\) a nonzero column representing direction \(i\).

For \(p=1\) use common coordinates where the nonzero direction \(a\) is \((1,0)\), keeping the same choice whenever \(a\) recurs. Take \(xe\) as a lift. Changing \(e\) by a suffix element removes \(ye\) modulo \(yS\), with a corresponding change of lift for \(xe\). What remains lies in the radicals of copies of \(L_a\) and the \(x\)-coordinates of the radicals of copies of \(F\). The latter must be retained: \(yF\) has codimension one in \(\mathfrak m F\). A nonzero vector there reduces to one copy and eliminates all \(L_a\) residuals using maps \(F\to L_a\). Otherwise, modulo the active radical line if present, any nonzero vector on the \(L_a\) copies likewise reduces to one passive copy. Its active component can be absorbed into that copy. All these fiber counts are zero or nonzero vector counts on successive quotients, with a factor for the free lifts.

When \(xe\) comes from an active \(L_a\), the resulting part involving \(e\) is one of

\[             K_{a,t}=R/(x^3,y-tx^2),\quad t\in k,\]

\[ E_a^+=\langle e,f:\mathfrak m^3 e=\mathfrak m^2 f=0,\ ye=xf\rangle,
                   \quad E_a=E_a^+/(yf).\]

The second line is an \(R\)-module presentation. The three cases are a residual on the active line, on \(F\), or on a passive \(L_a\), respectively. Each scalar \(t\) has the same lift count. If \(xe\) instead lifts a simple generator set \(x^2e=0\) in these descriptions: we obtain \(L_a\) or the square-zero truncations of \(E_a^+,E_a\).

\subsection{What information survives a tensor product?}\label{what-information-survives-a-tensor-product}

With a square-zero partner we may truncate both modules modulo \(\mathfrak m^2\). For \(K,G,E,E^+\) this gives respectively \(L_a,F\), a regular pencil of length two at \(a\), and the inclusion string of dimensions \((2,3)\). For \(B_D\) it gives \(F\) and, if \(d\ge3\), the projection string \((d-2,d-3)\). Indeed remove the two linear evaluation vectors from the space on the \(u_i\) and quotient the \(v_i\) by quadratic evaluations. The remaining pencil acts by coordinate multiplication by linear forms. Every nonzero form over the algebraic closure loses at most one coordinate, filled by a quadratic. Hence the pencil has full row rank everywhere and the excess of one forces a single projection string. These descriptions and the pencil Hom formula suffice: a balanced pairing is exactly a module map to the dual, and the image of a top vector can additionally have an arbitrary component in the target radical. More explicitly separate simple summands first. Between the remaining modules any map preserves the radical and has diagonal blocks a pencil morphism, with arbitrary lower block. Dualizing exchanges top and radical and transposes the maps. Tensoring with a simple just reads the top dimension.

Here is the full table for the remaining pairs. Let \(z\) indicate equal directions or membership of the single direction in \(D\). In the first entry \(h=|H|\) and \(\eta\) indicates \(D=H\) of size two.

\[\begin{array}{c|ccccc}
 &B_H&G_b&K_{b,s}&E_b&E_b^+\\ \hline
 B_D&dh+\eta&g&d+z&2d+z&f\\
 G_a&&3+z&2+z&4+z&5+z\\
 K_{a,t}&&&1+z+z[t=s]&2+2z&3+z\\
 E_a&&&&4+3z&6+z\\
 E_a^+&&&&&8+z
\end{array}\]

Here \(g=1+2d-\min(2,d-z)\) and \(f=1+3d-\min(3,d)+z[d\le3]\).

To verify the cyclic entries, tensoring with \(G_a\) or \(K_{a,t}\) means imposing its relations on the partner. On \(B_D\) the former removes the span of the two quadratic evaluations \(xy,y^2\) of rank \(\min(2,d-z)\). The latter removes the image of \(y-tx^2\), spanned by one vector with nonzero first layer and the \(d-z\) nonmatching terminal coordinates. Two \(K\)\textquotesingle s with distinct directions kill both first images by independence modulo squares. When their directions coincide their quadratic image survives precisely for equal parameters.

For either \(E\) type and a partner \(N\), put \(U=\mathfrak m^2N\) for \(E^+\) and \(U=yN+x^2N\) for \(E\). The relation \(ye=xf\) imposes the image of \(v\mapsto(yv,-xv\bmod U)\) on \(N\oplus(N/U)\). Subtract its rank to get

\[        \dim N+\dim(N/U)-\dim yN-\dim((x\ker y+U)/U).\]

For \(N=B_D\), \(\dim yN=1+d-z\). For \(E\), \(U\) contains all terminal coordinates and one first-layer vector. For \(E^+\) it consists of the quadratic evaluations, which contain the matching coordinate vector precisely for \(d\le3\) when there is a match. This accounts for the exceptional indicator. For the small partners use \(x,y\) along the same or exchanged directions. In \(E_b\) the nonzero actions in its own coordinates are \(e\mapsto xe\mapsto x^2e\) under \(x\), and \(xf=ye\) as a further basis vector. In \(E_b^+\) add the independent image \(yf\). Thus in the same direction \(y\) has rank one or two, and in the exchanged direction rank three in either case. This gives the displayed entries by the rank formula. The adapted basis choice for a direction is immaterial for \(G,E,E^+\): replacing \(x\) by a nonzero multiple plus a multiple of \(y\), and rescaling \(y\), preserves the cyclic relations for \(G\). For \(E^+\) the relation between the two generators is preserved by replacing \(e\) by a suitable combination of \(e,f\) and rescaling \(f\). For \(E\) the additional relation \(yf=0\) remains true. For \(K\) the coordinates are fixed once per direction.

Finally grade the two \(B\)\textquotesingle s by layers. Degree zero has dimension one and degree one has dimension \(d+h-2\). In degree two a balanced functional gives a matrix of values \(U_{ij}\) on \(u_i\otimes u'_j\). The column sums \(\sum_i c_iU_{ij}\) must be multiples of \(c'_j\), the multipliers being its values on \(e\otimes v'_j\). There is the analogous row condition and these are all the tests. Equivalently \(\det(c_i,c'_j)U_{ij}\) has zero row and column sums. The bipartite graph of nonzero determinants is complete minus a matching, connected except in the stated two-by-two case. The incidence rank is \(d+h-1-\eta\) in every characteristic, by a spanning forest. In degree three only matching directions can give nonzero values on \(v_i\otimes u'_j\) or \(u_i\otimes v'_j\) by balancing on the preceding layer. Balancing on \(e\otimes v'_j\) or \(v_i\otimes e'\) kills the sole possible term in each column or row. Degree four vanishes as well. Adding dimensions proves the first entry.

\subsection{Summing without independence assumptions}\label{summing-without-independence-assumptions}

Each terminal pencil is selected once, even when many suffixes use it. Sum the extensions conditionally as above. The table requires only equality among the rational directions and, for \(K\)\textquotesingle s over one direction, equality among the \(t\)\textquotesingle s. Sum the latter by falling factorials from \(q\) choices and the former jointly with all pencil parameters by the Hall calculation. Every other factor is rational in \(q\) for large fields. The same zeta argument as for length four upgrades this to an integer polynomial.

\subsection{All choices of diagonal scalars}\label{all-choices-of-diagonal-scalars}

The mixed counts have a useful common explanation. This also relates the counterexamples to Mozgovoy\textquotesingle s conjectures on nilpotent endomorphisms of projective representations. Here all multiplicities are one, so an element is nilpotent exactly when its diagonal vanishes.

Use commuting variables \(z_i\) with \(z_i^2=0\). For a vertex subset \(B\) let \(z_B=\prod_{i\in B}z_i\) and let \(J_B\) be the radical in the corresponding corner, using all paths between retained vertices. Suppressing other vertices amounts to factoring such paths at retained interior vertices. This cannot increase the longest path. Put

\[           H=\sum_B \frac{C_J(B)}{|J_B|}z_B,\quad H(0)=1.\]

For any set \(\Omega\subseteq k^2\) of allowed diagonal pairs, the number of commuting pairs on \(B\) with those diagonal restrictions is

\[                        |J_B|[z_B]H^{|\Omega|}.\]

Indeed fix the diagonal pairs as colors. Conjugate both operators simultaneously by \(1+U\), with \(U\) supported on paths joining unequal colors, to eliminate all entries joining unequal colors. At each path length the lower terms in the commutation equation between unequal colors vanish, since a product of two normalized shorter entries requires equal colors throughout. Thus the entry pair is proportional to the nonzero color difference. The one free conjugator entry removes it uniquely. Equivalently the normalized pair and arbitrary such conjugator entries parametrize the original pairs bijectively by induction. This gives \(q\) per unequal path. Each color class separately gives its radical count after subtracting the scalars. Division by \(|J_B|\) therefore gives the displayed coefficient.

Taking independently the scalar options zero, arbitrary and nonzero proves the polynomiality assertion for all nine combinations at length at most five. It also proves the comparison of Hennecart and Perry\textquotesingle s Conjecture 5.1 for scalar multiplicities in every length: the mixed formula is triangular on subsets with nonzero diagonal, and a rational function taking integral values on all prime powers must be polynomial by division at infinity.

Let \(I_B\) count absolutely indecomposable pairs consisting of the projective with support \(B\) and one nilpotent endomorphism, up to isomorphism. For nonempty \(B\),

\[                     I_B=(q-1)^{1-|B|}[z_B]\log H.\]

Indeed Burnside\textquotesingle s lemma counts orbits of nilpotents using commuting units. This gives their series by replacing every \(z_i\) by \(z_i/(q-1)\) in \(H^{q-1}\). Krull-Schmidt decompositions have disjoint supports, so its ordinary formal logarithm selects indecomposables. They remain indecomposable over extensions: their local endomorphism ring maps onto \(k\) via any occupied diagonal entry, hence its residue division algebra is \(k\). The nilpotent kernel stays nilpotent and the quotient stays a field under base change.

Choose a scalar counterexample to finite rational lists at length at most six with the fewest vertices. Every proper corner therefore admits such a list. The full-support term of each power above is a nonzero polynomial multiple of the full-support term of \(H\), plus expressions on proper corners. The logarithm has the same property with multiplier one. Consequently the same support defeats finite rational lists for all nine counts and for \(I_B\). Since \(3^{2h}\) runs over the extensions of \(\mathbb F_9\), this contradicts both Conjectures 1 and 2 of Mozgovoy even over one fixed base field.

\section{Moving one dimension separates the counts}\label{sec:8}

\begin{statementblock}{Theorem}{separate}{Separation on one quiver}

Let \(\mathcal N\) be the nilpotent elements of \(A\). Given any system as in the universality theorem, one can construct a single quiver of longest path five with a multiplicity vector \(d\) in \(\{1,2\}\) such that the following hold.

\begin{itemize}
\tightlist
\item
  For every \(0\le e\le d\) the count of commuting pairs in \(J\times J\) is in \(\mathbb Z[q]\).
\item
  At \(d\), each of the other fifteen ordered choices from \(J,\mathcal N,A,A^\times\) for the two operators separately has the recovery and rationality properties of the universality theorem.
\item
  On the very same quiver, changing only the multiplicities and preserving the total at each arm gives universality for all sixteen choices.
\end{itemize}

\end{statementblock}

Thus \href{https://arxiv.org/pdf/2208.07738\#page=16}{Hennecart and Perry\textquotesingle s Conjecture 5.1} fails. Use the curve above. Even knowing polynomiality of every smaller radical count and the full one leaves the mixed count outside every finite list of rational functions over the extensions of \(\mathbb F_9\).

The change to the two arms is small. Move one dimension from each middle to its center. In reading order the dimensions become

\[                       (2,1,1),\quad (2,1,2).\]

With zero diagonal blocks, a one-dimensional middle allows a nonzero product only in a single direction. A free nilpotent diagonal block can restore the missing direction.

\subsection{Testing the first two layers}\label{testing-the-first-two-layers}

Swap the operators if necessary so that \(X\) is allowed nonzero nilpotent parts. The allowed scalar set for each operator is respectively \(\{0\},\{0\},k,k^\times\). Let \(s\) be the product of the two set sizes. An isolated scalar on each side, compared by a cut arrow as before, fixes a common pair \((\lambda,\mu)\) in \(s\) ways. Write \(u=x-\lambda,v=y-\mu\), and \(\mathfrak m=(u,v)\). If \(Y\) is radical then \(\mu=0\).

Use the previous frames and copies. On each side include one extra arm of dimensions \((1,2)\) in reading order. Compare all tips, including these new tips, with the opposite scalar and require the maximum total. Thus \(u,v\) kill the tips. For each extra arm require quotient dimension one modulo \(\mathfrak m\), measured at its center against the opposite scalar. A different scalar pair at its center would leave quotient dimension two. Hence the two images of the center span the tip, realizing

\[                     F=R/\mathfrak m^2\]

in exactly \(|\mathrm{GL}_2(k)|\) ways per extra arm.

Test every original arm \(M\) at its center against the opposite scalar and against \(F\). Request totals of one and three per arm respectively. Indeed, writing \(t=\dim M/\mathfrak m M\), we have \(\dim M/\mathfrak m^2 M\le3t\). Equality is forced throughout. Since \(\dim M\le5\), every \(t\le1\), so every \(t=1\).

The simultaneous generalized \((\lambda,\mu)\)-space \(H\) therefore has a cyclic generator and successive dimensions starting with \(1,2\). To see the splitting over \(k\), take the stable kernels and images first for \(u\), then for \(v\). On the common kernel of sufficiently high powers the ideal \(\mathfrak m\) is nilpotent, while on each other summand one generator is invertible. Tensoring such a summand with any module supported at \((\lambda,\mu)\) gives zero.

\subsection{Canceling extra eigenvalues with a leaf}\label{canceling-extra-eigenvalues-with-a-leaf}

A left arm is either \(H_W\) or \(F\) plus a different one-dimensional scalar pair. Attach one private scalar on the right to each left center. If its cut exponent \(e\) is zero give it weight \(2\), and if one give it weight \(2-s\). These are the only possibilities. With \(l\) leaves and total exponent \(i\), the weight \(2^{l-i}(2-s)^i\) is applied after recovering the counts by totals. Thus this uses just one further arrow kind.

For a left module matching \(j\) possible scalar pairs, the leaf sums to

\[                     2(s-j)+(2-s)j=s(2-j).\]

The desired case has \(j=1\) and the unwanted case \(j=2\). After division by \(s^l\) only the desired case remains. The argument works even for \(s=1\).

Each center pair now gives dimension three or four. Enforce the two prescribed totals as before. A right \(H\) of dimension three gives no incidences. One of dimension four, or with \(\mathfrak m^3H\ne0\), gives a quotient modulo \(\mathfrak m^3\) of type \(H_{W'}\) and permits only one incident point. Both contradict the three distinct frame neighbors. Thus the right module is \(H_Z\).

\subsection{Counting the new flags}\label{counting-the-new-flags}

Write \(S\) for middle plus tip, \(T\) for the tip, and \(d'\) for the dimension of one arm. Each admissible flag contributes the same factor as before, with block sizes \(2,1,d'-3\) in the stabilizer. This follows by the same adapted basis count. The shifts have the prescribed scalar eigenvalues and their nilpotent parts preserve the flag. A pair is nilpotent operator by operator exactly when its diagonal blocks are, since \(J\) is nilpotent.

In all cases \(T\) is in the common kernel and \(S\subset\mathfrak m H\), since a vector outside \(\mathfrak m H\) generates. In fact

\[                 T\subset S,\quad \mathfrak m^2H\subset S,
               \quad \dim S/\mathfrak m^2H=1.\]

On the right \(T=\mathfrak m^2H\) by the kernel computation above. On the left, if \(\mathfrak m S\ne0\) it equals \(\mathfrak m^2H\) and lies in \(S\). Otherwise \(S\) is the common kernel, since the latter has dimension at most two. Indeed the left multiplication pairing on \(\mathfrak m H/\mathfrak m^2 H\) is a nonzero symmetric form with one-dimensional target, and the extra kernel is its radical.

When \(Y\) is radical the line defining \(S\) must be the direction of \(v\) because \(vH\subset S\). This suffices, since \(vS\subset\mathfrak m S\subset T\) and \(vT=0\). The right tip is unique. On the left \(T=\mathfrak m^2H\) unless the direction of \(v\) is in the radical of the form. At this one exceptional projective point all \(q+1\) lines of \(S\) work. This is precisely the earlier copy calculation.

When neither operator is radical any of the \(q+1\) lines defining \(S\) works. On the right there is one tip per line. On the left there is again just one unless the form has rank one and the line is its kernel. In that case there are \(q+1\) tips for that line. Thus a left point has \(q+1\) or \(2q+1\) flags according to whether its form has rank two or one. This argument uses no division by two.

Divide out the known scalar, basis, probe and right flag factors. With \(m\) point labels before copying, the unknown configuration counts \(h_j\) according to the number \(j\) of rank-one points now occur as

\[           \sum_{j=0}^m h_j(q)(q+1)^{b(m-j)}(2q+1)^{bj}.\]

Modulo \((q+1)^b\) only the last term remains. Multiply by the inverse of \((2q+1)^{bm}\), possible since \(2q+1=2(q+1)-1\). The least nonnegative residue is \(h_m\) by the previous bound. Subtract the term, divide by \((q+1)^b\) and repeat. This also preserves eventual rationality on any unbounded set. The inverse can be an integer polynomial in \(q\) by truncated binomial expansion. After multiplication by it and division by \((q+1)^b\), the result is an integer plus \(O(1/q)\), so the integer must eventually equal the polynomial part by bounded denominators. This recovers the remainder as a rational function. All exponents and bit costs remain polynomial. Summing the recovered counts and removing the frames proves the second assertion.

To obtain the third assertion move the dimension back to each middle, restoring the original \((1,2,1)\) and \((1,2,2)\). Keep the same probes, leaves and cut edges. Now \(S=\mathfrak m H\). The tests still work. For two radical operators \(T=\mathfrak m^2H\) is forced. With one radical operator the original exceptional point rule applies. With neither radical, the right tip is unique and the left tip is any line in the common kernel, giving \(q+1\) choices for a rank-one form and one otherwise. Hence ordinary separation to base \((q+1)^b\) suffices. Choose the repetition bound \(B\) at the outset to cover both multiplicity vectors and all diagonal choices.

\subsection{Why the radical count stays polynomial}\label{why-the-radical-count-stays-polynomial}

\textbf{Lemma.} In reading order let each left arm have multiplicities at most \((2,1,1)\) and each right arm at most \((2,1,2)\), coordinatewise. Also allow isolated scalar vertices and one-arrow arms of multiplicities at most \((1,2)\) on either side. Cut arrows may join any vertices across the cut, always from left to right. For each such fixed quiver the number of commuting radical pairs belongs to \(\mathbb Z[q]\). Zero multiplicities are allowed and paths through them are retained.

\textbf{Proof.} Use the cut calculation, reversing and transposing on the left. It suffices to count arm assignments jointly with the tensor dimensions of all their suffixes, including the whole arms. A zero-space vertex still contributes its suffix. Write \(R=k[x,y]\) and \(\mathfrak m=(x,y)\).

A module killed by \(\mathfrak m^2\) is a pencil from the top to the radical, with simple summands separated if needed. Tensoring against it truncates the other module modulo \(\mathfrak m^2\). For two such modules the tensor dimension is the dimension of maps to the dual partner. After removing simples these are pencil morphisms with an arbitrary extra block from top to radical. Duality transposes the arrows and exchanges source and target. Thus only Kronecker types with shared point labels are needed. Tensoring with a simple measures top dimension.

Write \(C,U,T\) for the center, middle and tip spaces. If the two maps \(U\to T\) vanish, take the arbitrary pencil \(C\to U\oplus T\). All proper suffixes are trivial modules. Otherwise, if the two maps \(C\to U\) vanish, take the pencil \(C\oplus U\to T\) with the restriction \(U\to T\) recorded. For a fixed type of this pencil the orbit size gives its assignment count. Multiply by the fraction of source lines whose restriction to the full target has the specified nonzero type. Indeed basis change is transitive on the lines. For arrows \(A,B\) write \([d]_q=(q^d-1)/(q-1)\). A nonzero proportional restriction of direction \(p\) occurs on

\[      [\dim\ker(aA+bB)]_q-[\dim(\ker A\cap\ker B)]_q\]

lines, where \((a,b)\) annihilates \(p\). These dimensions depend only on the pencil type and equality with \(p\). Subtract all proportional and zero restrictions from the total number of lines to count the independent ones, which form one type. This includes the one-arrow case, or one may simply use its pencil. These cases cover every zero multiplicity.

Otherwise commutation on the two-step path equates two outer products. The nonzero incoming and outgoing pairs must both be proportional to the same direction \(p\in\mathbb P^1(k)\). Indeed, for linear combinations \(x,y\) with the outgoing \(x\) map nonzero, the equality \(x_{\rm out}y_{\rm in}=y_{\rm out}x_{\rm in}\) forces \(x_{\rm in}\ne0\) and the same proportionality on both sides. Fix coordinates \(x,y\) adapted to each \(p\) once, making its direction \((1,0)\). For \(a=\dim C,b=\dim T\), there are \((q^a-1)(q^b-1)\) choices per direction.

Choose a center basis \(e,f\) with \(xe\) nonzero modulo \(T\) and \(xf\) zero modulo \(T\). Put \(u=xe,v=xu\) and complete \(v\) by \(w\) in \(T\). Subtract a multiple of \(u\) from \(f\) to remove the \(v\) component of \(xf\). Besides \(xe=u,xu=v\) the only possibly nonzero actions are

\[ ye=\delta v+\epsilon w,\quad xf=\gamma w,\qquad
 yf=\zeta v+\eta w.\]

Omit \(f\) or \(w\) when unavailable and set the corresponding coefficients to zero. Each tuple of remaining coefficients has \(q^{a+b-1}\) lifts, from the tip part of \(xe\) and the removed component of \(xf\). The middle suffix is the two-dimensional string at \(p\) plus \(b-1\) simples.

For the whole arm modulo \(\mathfrak m^2\) remove \(v\). If \(r=[\gamma:\eta]\) exists, the pencil from \(e,f\) to \(u,w\) is triangular with diagonal directions \(p,r\). For \(r\ne p\) it splits into those two strings by distinct linear factors of its determinant. For \(r=p\) the \(x\) map is invertible and the relative \(y\) map has square zero and rank \([\epsilon\ne0]\). If \(r\) is absent we have the string at \(p\) when \(\epsilon=0\), or \(R/\mathfrak m^2\) otherwise, plus unused simples.

Only tensors of two untruncated arms remain. On the left \(w\) is absent. If \(\zeta=0\), we have, up to unused simples, \(K_{p,t}=R/(x^3,y-tx^2)\) with \(t=\delta\). If \(\zeta\ne0\), change \(e\) by a multiple of \(f\) and rescale \(f\). The result is

\[ D_p=\langle e,f: ye=xf=0,\ yf=x^2e\rangle_R .\]

These relations imply \(x^3e=y^2f=0\), leaving precisely the four basis vectors \(e,xe,x^2e,f\).

Let \(N\) be the right arm of dimension \(n\). Use the \textbf{left} coordinates \(x,y\) in the following two identities. Tensoring the presentations gives

\[ \dim(K_{p,t}\otimes_R N)=n-\operatorname{rank}(y-tx^2),\]

\[ \begin{aligned}
 \dim(D_p\otimes_R N)&=2n-\operatorname{rank}y-\operatorname{rank}x-\operatorname{rank}L,\\
 L:N&\longrightarrow N/yN\oplus N/xN,\quad z\longmapsto(-x^2z,yz).
 \end{aligned}\]

If the right direction differs from \(p\), then \(y\) is nonzero on both adjacent steps on the right. Its rank is \(2+[r\text{ exists and }r\ne p]\), unchanged by subtracting \(tx^2\), since the second step already spans \(v\). Also \(x^2N\subseteq kv\subseteq yN\). The second answer is therefore \(2n-\operatorname{rank}y-\dim\mathfrak mN\), with \(\dim\mathfrak mN=2+[(\epsilon,\gamma,\eta)\ne0]\) in the right coordinates. Here \(r\) always denotes a projective point in the common direction space, written above in coordinates adapted to the right arm.

For matching directions put

\[ R_t=\operatorname{rank}\begin{pmatrix}\delta-t&\zeta\\
                 \epsilon&\eta\end{pmatrix},\qquad
 \alpha=[R_0=\operatorname{rank}(\epsilon,\eta)] .\]

The first answer is \(n-R_t\). In the second answer \(\operatorname{rank}y=R_0\) and \(\operatorname{rank}x=2+[\gamma\ne0]\). The last rank is

\[ \operatorname{rank}\begin{pmatrix}
 \alpha&0\\
 {[\gamma=0]}\epsilon&[\gamma=0]\eta
 \end{pmatrix}.\]

Indeed \(\alpha\) says \(v\notin yN\) and only the \(w\) component of \(yN\) can survive modulo \(xN\), and then only when \(\gamma=0\).

For \(\eta\ne0\) we have \(R_t=2-[t=\delta-\zeta\epsilon/\eta]\). For \(\eta=0\) the rank is two if \(\epsilon\zeta\ne0\), one if exactly one of them is nonzero, and \([t\ne\delta]\) otherwise. Thus each right arm needs at most one scalar label, uniform as \(\delta\) varies. Count zero and nonzero coordinates separately where required, using \(q-1\) scales per existing \(r\). Sum scalar labels by equality patterns within each direction with zero distinguished. Sum directions jointly with all rational pencil parameters and sum the remaining closed points by the shared Hall calculation. No independent averaging over repeated labels is used. This gives a rational function for all sufficiently large fields and the zeta argument upgrades it to \(\mathbb Z[q]\) for every field.

\section{Field arithmetic with multiplicity one}\label{sec:9}

\begin{statementblock}{Theorem}{scalaruniversality}{Scalar universality}

The universality theorem holds at path length six with all multiplicities one. The same quiver works with each operator independently radical, arbitrary or invertible. We use parallel arrows here.

\end{statementblock}

In fact one may impose \textbf{any joint restriction on the diagonal blocks} that admits at least one common scalar pair. This means that for some \((a,b)\in k^2\) the blocks \((aI,bI)\) are allowed simultaneously at all vertices. The restriction may depend on the field and couple different vertices and operators. Neither the construction nor the decoder needs to know it. This freedom also preserves the eventual rationality assertion.

There are two ideas. We enforce the same local module conditions even when an arithmetic test is unused. This forces every diagonal to be the same scalar pair. For arithmetic we allow a variable number of ways to certify each gate. Five totals across the entire circuit remove all these multiplicities exactly.

\subsection{Selecting the arms before doing arithmetic}\label{selecting-the-arms-before-doing-arithmetic}

Use the four-vertex left points and the five-vertex right chords from the scalar counterexample. Each chord has its own two ordered branches. A branch without its center is a two-dimensional string. Use additional strings on either shore for labels. As always read the left side backwards with transposed maps. Include every possible diagonal entry in the digit bound, even in the radical case. A joint restriction changes which internal assignments are counted but leaves all cut equations independent once the internal data are fixed.

Mark a scalar on each shore. Require tensor dimension one between them and tie every arm tip to the opposite mark by the same test. This fixes a common pair \(\lambda\). Subtract it from both operators componentwise and put \(\mathfrak m=(x,y)\). A test against a mark now reads the top dimension \(\dim M/\mathfrak m M\). Only the primary summand at the origin contributes. Indeed the commuting actions split over the maximal ideals of the finite-dimensional image of \(k[x,y]\), and on every other summand \(\mathfrak m\) acts surjectively. The top is nonzero whenever the module contains a tied tip.

Make \(F=k[x,y]/\mathfrak m^2\) on each shore using a scalar center and two tied scalar tips. Require top dimension one. A different pair at the center would leave the two tips alone at the origin. Thus the images of the center must be a basis of the tip space, with \(|\mathrm{GL}_2(k)|\) choices. Now test every string, including the two branches of each chord, and every three-dimensional point suffix against the opposite \(F\). Require

\[              e(M,F)=\dim M/\mathfrak m^2 M=\dim M .\]

This maximum puts the entire suffix at the origin and kills all quadratic actions on it. Require top one on each string.

Next require top one on each whole point and chord. For a point the suffix cannot have zero action. Otherwise a center at the origin would supply at most two images to span a three-space, and a center elsewhere would leave top three. We can therefore require top two on every point suffix by a maximal total. A different diagonal at either kind of center would now leave top two at the origin, from the point suffix or the two strings. This forces every scalar vertex to have pair \(\lambda\). All tests just described use separate totals in the indicated order of extrema, independently of the field.

In particular each point has successive dimensions \(1,2,1\) as before. Each string is \(L_a\) for a direction \(a\in\mathbb P^1(k)\), with \(q-1\) choices. Since

\[                    e(L_a,L_b)=1+[a=b],\]

we can compare arbitrary labels by using opposite copies tied by equality. In a chord the first arrow pair on each branch is proportional to the string direction by commutation. Cyclicity says exactly that both multipliers are nonzero and the directions are distinct. Conditional on the two strings this gives \((q-1)^2q^4\) choices, including the two free length-two entries per branch. Tie the ordered endpoints to the requested labels by comparisons. The point-chord tensor dimension is three plus the incidence indicator. Use separate kinds for required equalities, inequalities and incidences. Take a maximal, minimal and maximal total respectively.

\subsection{Calibrating the same count}\label{calibrating-the-same-count}

Keep the local module tests even when an arithmetic branch is unused. To disable that branch sum over its arithmetic totals, including all equality ties between copies, endpoint ties, incidences and marks. The resulting mass for a single common shift is a known product.

\begin{itemize}
\tightlist
\item
  Each unused chord has \(q(q+1)\) ordered pairs of distinct directions, with \((q-1)^4q^4\) lifts per pair. An unused string outside a chord has \((q+1)(q-1)\) lifts.
\item
  Each unused point contributes its common flag factor times \((q+1)(2q+1)+q^2(q+1)\), summing the conic and off-conic weights.
\item
  The two copies of \(F\) contribute \(|\mathrm{GL}_2(k)|^2\).
\end{itemize}

In particular disable \textbf{all} branches. Divide the resulting sum of digits by this product. The quotient is exactly the number of allowed common shifts, since shifting induces a bijection on all the surviving internal assignments. It is positive by hypothesis. Divide every selected digit by this quotient. We have recovered the radical calculation, using no extra query. Even if the restriction varies irregularly with \(q\), a rational count on an unbounded set makes this quotient eventually rational there by digit separation.

\subsection{Two tests for multiplication}\label{two-tests-for-multiplication}

For \(q\ge7\) fix three distinct labels \(0,1,\infty\), with \((q+1)q(q-1)\) choices. A change of frame on the parameter line acts projectively on quadratic coordinates. Finite labels have coordinates \([1:a:a^2]\), and infinity is \([0:0:1]\). In either this frame or the one interchanging zero and one we use the test

\[                  ab=cd,\quad a\ne b,\quad c\ne d\]

on nonzero finite labels. Require a point on the three chords \((a,b),(c,d),(0,\infty)\). The first has equation \(Z-(a+b)Y+abX=0\). Its intersection with the last is uniquely \([1:0:-ab]\), off the conic. Thus a successful test has constant point weight even if the first two chords coincide.

To impose \(sz=w\) on \textbf{arbitrary nonzero} labels, choose nonzero \(v,t\) and use just

\[                     sv=1t,\quad tz=vw .\]

These force \(w=sz\). Conversely \(t=sv\) works precisely when

\[                    v\notin\{0,s,1/s,z/s,w\}.\]

The four nonzero exclusions are exactly the endpoint inequalities. In particular \(s=1\) is harmless. The witness count \(N\) is \(q-r\) for some \(2\le r\le5\). We will remove it without determining which exclusions coincide. For example, over \(\mathbb F_7\) the inputs \((s,z)=(1,1)\) leave five choices, while \((2,3)\) leaves two. A constant divisor per multiplication would fail.

\subsection{Arithmetic with nonzero labels}\label{arithmetic-with-nonzero-labels}

Division is multiplication read backwards. For \(x\ne0,1\) invert successively in the first, second and first frames. This gives

\[                   \frac{1}{1-1/(1-1/x)}=1-x .\]

All three inversions use nonzero labels in their respective frames. For nonzero \(A,B,C\) impose \(A+B=C\) by taking \(x=A/C\), excluding \(x=1\) and requiring \(B/C=1-x\). Apart from the multiplication witnesses the intermediate labels are unique.

Represent a wire by \(u-v\) with \(u,v\) nonzero. It has \(q-2+[u=v]\) representations, so one equality total suffices to divide out all wire choices. Check zero by equality and one by \(v+1=u\). Swapping a pair negates it. Binary addition and multiplication gates expand into signed sums of at most six nonzero terms, including the output pair. For instance \((u-v)(a-b)=c-d\) asks for

\[                       ua+vb+d=ub+va+c .\]

Use the multiplication tests to form the individual products. Starting at a free nonzero label, add the positive terms and subtract the negative terms, requiring nonzero running labels and a return to the start. A subtraction uses the same addition relation backwards. A false equation has no lift. For a true equation the offset has \(N=q-r\) choices, where \(r\) is the number of distinct partial sums before the final return, including the initial zero. Indeed the offset must avoid their negatives. Equivalently \(r\) counts the distinct running labels, and \(1\le r\le6\).

\subsection{Five totals remove every witness count}\label{five-totals-remove-every-witness-count}

The following device works for any fixed finite set of possible positive fiber sizes. Here they lie among \(q-1,\ldots,q-6\). Suppose a witness has \(N\) choices. For each of five private probes arrange \(N\) choices with exactly one marked. Give that choice weight \(1+z_i\) for probe \(i\) and every other choice weight one. The sum over the probes is then \(\prod_{i=1}^5(N+z_i)\). We need only the \textbf{total} number of marks of each index, since a total \(j\) gives weight \((1+z_i)^j\).

\begin{itemize}
\tightlist
\item
  For a multiplication witness repeat the two tests independently on the same inputs and output. Mark equality of the new \(v\) with the original. The other label \(t\) is forced. The replicas need no probes of their own.
\item
  For an offset take a finite label unequal to every running label. There are \(q-r\) choices and zero is always available. Mark zero.
\end{itemize}

Put

\[          D(T)=\prod_{r=1}^6(T-q+r),\qquad
          P(T)=\frac{D(T)-D(0)}{T}.\]

Specialize the elementary symmetric functions of the five \(z_i\) to the corresponding coefficients of the monic quintic \(P\), so \(\prod_i(T+z_i)\) becomes \(P(T)\). For every possible \(N\) we have

\[                         N P(N)=-D(0)\ne0 .\]

Thus each witness contributes the same known factor. Sum first over the multiplication witnesses for fixed running labels, then over the offsets. The numbers of calls of both types are fixed by the circuit. Divide by the resulting power of \(-D(0)\), the wire multiplicities and all common arm and frame factors. This leaves exactly one contribution per solution.

No roots or approximations are needed. After the required tests, and for each fixed wire equality total, the generating polynomial is symmetric by the probe construction. In five variables and degree linear in the circuit size there are polynomially many monomials. Subtract successive leading monomials using products of elementary symmetric functions in lexicographic order. The change of basis is unit triangular with polynomial-bit entries by the multinomial bound, and its inverse has polynomial-bit entries by minors. Thus specialization has polynomial bit cost. Use a constant number of kinds, with distinct kinds for comparisons, incidence requirements and recorded statistics. Before digit replication only linearly many vertices and tests are needed. Include the redundant test \(1\cdot1=1\) so that even an empty circuit uses a point. For a fixed circuit the result is a ratio of two linear forms in the digits with coefficients rational in \(q\), the denominator coming from calibration. This proves the eventual rationality assertion.

\subsection{The four small field sizes}\label{the-four-small-field-sizes}

Include separate test kinds for each \(q_0=2,3,4,5\), so these are parts of the same quiver. Compile the circuit over each fixed field into Boolean gates by its constant-size operation tables, checking input encodings for validity. Use one encoding per field element. At \(q=q_0\) pin all \(q_0+1\) conic labels by pairwise inequalities on a list of anchors. This gives \((q_0+1)!\) choices. Inequalities against anchors restrict a label to any chosen subset. Use two colors for bits, with a third for auxiliary labels. Negation is inequality on bits. A not-all-equal test on three bits uses a triangle of three-color labels with each vertex unequal to its respective input. There are two lifts for a valid test and none otherwise. To require \(c=a\lor b\), impose the three not-all-equal tests on

\[ (c,\neg a,0),\quad(c,\neg b,0),\quad(a,b,\neg c).\]

This checks the truth table with constant multiplicity. Divide by all known factors to recover the answer.

Disable all other branches as in calibration. In particular the unused large-field chords keep their top tests. At \(q=2\) each still has six possible ordered direction pairs. Dropping cyclicity could instead admit a center with a different diagonal and invalidate calibration.

\subsection{Trading one query for simple quivers}\label{trading-one-query-for-simple-quivers}

For radical pairs, polynomially many nonadaptive queries on simple quivers suffice, still with scalar multiplicities, longest path six and any prescribed fixed minimum undirected girth. Here the queries may depend on \(q\).

Use the original radical point and chord selections, omitting the diagonal tests and \(F\). Replicate the top tests by independent private scalar leaves. Divide out the known dimension powers on all cut edges. Interpolation in \(q^j\) for \(j\) leaves per test within each kind gives its total. After the selections remove common arm factors as before.

First make the left points uniform. A private right chain of three scalars with top one on the chain and its two-dimensional suffix has nonzero proportional arrow pairs. It has \((q-1)^2q^2\) lifts per direction. Tensoring with a point gives dimension three if the point is that conic direction and two otherwise. Indeed its quadratic image is one line, which survives exactly when all the point relations vanish on that direction. After common factors, \(j\) independent chains thus multiply the point weight by \((2q)^j\) on the conic and \((q+1)^j\) elsewhere. Interpolate the total number on the conic to remove the point weights, including on internal points below.

The remaining edge matrices are \(W=\mathbf J+(q-1)A\), with \(\mathbf J\) all ones and \(A\) either equality of directions or point-chord incidence. For incidence take one column per unordered chord. Its two orientations contribute a constant factor on internal chords, and endpoint constraints can still use the ordered branches at terminal chords. In either case \(W^{\mathsf T}W\) is a positive multiple of the identity plus a positive multiple of \(\mathbf J\), since distinct chords meet in one point. Odd paths give \(W(W^{\mathsf T}W)^j\). Normalize by the larger eigenvalue to power \(j\) and interpolate in the ratio of the two eigenvalues to power \(j\). This recovers all linear combinations of \(W,W\mathbf J\) since for each kind the objective is homogeneous of degree the number of edges in their two coefficients. For equality, \(W\mathbf J\) is constant, so every binary comparison or marked total can be imposed. For incidence recover \(W\) itself.

For \(q\ge7\) impose the binary comparisons first. To test concurrence we must allow coincident finite chords. For each test add \(j\) uniform points, each adjacent to its first two chords. The sum for one point is

\[         q^2+q+1+2(q-1)(q+1)+(q-1)^2 c ,\]

where \(c=q+1\) for identical chords and \(c=1\) otherwise. Interpolate the number of tests of the first type. The baseline chord through infinity is always distinct. Now use a separate number of uniform points adjacent to all three chords. Each gives

\[ q^2+q+1+3(q-1)(q+1)+ (q-1)^2(c+2)+(q-1)^3[\text{concurrent}]\]

by expansion. For identical finite chords concurrence is automatic, so divide out their now known contribution. For the other tests the two values are distinct and positive. Interpolate the number of successes and require all. Then apply the five-total calculation. For smaller fields use just the Boolean construction.

Perform the interpolations jointly within each kind. There are constantly many stages of polynomial degree, with polynomial bit cost by integer powers and determinant bounds. All evaluation counts can be fixed in advance. Use fresh internal vertices on every odd path, starting the interpolation at arbitrarily large lengths. The remaining attachments are trees. Every interaction points from left to right, so stretching undirected paths does not increase the directed path bound.

To ensure length exactly six in every query, even in the Boolean case, include a disjoint point and chord joined by a single cut arrow. Leave this tree edge unstretched. Include the two arms in the same top and point-weight interpolations. After removing common arm and edge factors, each ordered chord gives a sum of \(q^2+q+1+(q-1)(q+1)\) over the uniform point, since its line contains \(q+1\) points. Divide out this sum times \(q(q+1)\) for the ordered endpoints.

\section{One extra dimension suffices}\label{sec:10}

\begin{statementblock}{Theorem}{double}{One double vertex}

The length-five universality theorem holds with just one vertex of multiplicity two and every other multiplicity one. For each operator independently require its diagonal blocks to be zero, nilpotent, arbitrary or invertible. The same quiver and decoder work for all sixteen choices and for any unknown joint diagonal restriction admitting a common scalar pair. The quiver is independent of the field.

\end{statementblock}

Only the left points change. Their arithmetic role is to witness nonzero products. Every point we request is therefore off the conic. We can afford to lose the entire conic if this saves a step on each path.

In reading order send every scalar point center to the \textbf{same} two-dimensional middle, with a single arrow from there to a scalar tip. The three-dimensional suffix \(M\) is now shared. Keep all top and \(F\) tests, testing this suffix just once. The same argument gives \(\mathfrak m^2 M=0\) and \(\dim M/\mathfrak m M=2\). In particular \(W=\mathfrak m M\) is a line. The shifted actions give two forms on \(M/W\) with values in \(W\). We need them independent.

Attach one private opposite string \(L_a\) with all the usual string tests. For fixed remaining data, \(e(M,L_a)\) is three if the linear form vanishing in direction \(a\) acts by zero on \(M\), and two otherwise, since \(\mathfrak m^2 M=0\). The two actions cannot both vanish. If dependent they give three at exactly one direction, and if independent at none. From the total over all directions subtract \(q+1\) times the dimension-three subtotal. This cancels the dependent case and leaves \((q+1)(q-1)\) per independent pair. Even a joint restriction on the diagonals cannot bias this subtraction, since the probe\textquotesingle s diagonal is already fixed.

The common kernel of the independent actions is exactly \(W\). The tied tip lies in it, so it is \(W\). Consequently both shifted operators vanish on the quotient by the tip, which is the double diagonal block. This proves scalarity without first triangularizing that block. The two forms give one factor \(|\mathrm{GL}_2(k)|\) for the entire quiver.

Use these forms as coordinate rows. For each center the two first images in the middle form the columns of a symmetric matrix by commutation. The top test requires its determinant to be nonzero. Its three entries are the quadratic coordinates of the point, so each off-conic point has \((q-1)q^2\) lifts including the two free entries to the tip. Different centers use different paths even at the shared suffix. Thus the point weights multiply conditional on the forms.

Apply the private string subtraction to both the numerator and the calibration sum \textbf{before} division. For calibration replace the scalar point factors by \((q-1)q^4\) per center, since there are \(q^2\) off-conic positions. Include the shared basis and private string factors once each. Every chord stays cyclic even in the four small fields. The new tests have boundedly many kinds and do not increase the path length.

\subsection{What an unknown restriction can hide}\label{what-an-unknown-restriction-can-hide}

Apply either construction to \(x^3-x=y^2\). Along \(q=3^{2h}\), for each fixed rational function \(f\) and all sufficiently large \(h\), \textbf{no} diagonal restriction admitting a common scalar pair gives count \(f(q)\). Indeed, even if one chose such a restriction separately at infinitely many field sizes, the decoder would make the curve count eventually rational on that set. This contradicts the value \(q\pm2\sqrt q\). The same conclusion holds for any fixed finite list.

Some promise is essential. For any fixed acyclic quiver and all sufficiently large fields prescribe distinct first scalars at distinct vertices and prescribe the second diagonal to be zero. Every first operator with those blocks commutes with exactly one radical second operator, namely zero. On a shortest path with nonzero second entry, commutation would multiply that entry by a nonzero scalar difference and give zero. Thus this nonempty restriction always gives \(q^{\dim J}\), regardless of the intended encoding.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed the arguments, examined related work and drafted the manuscript. Separate AI readers examined the central arguments. The work has not undergone external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{{Nil}26}

\bibitem[BB00]{motives}
Prakash Belkale and Patrick Brosnan.
\newblock Matroids, motives and conjecture of {Kontsevich}, 2000.
\newblock \url{https://arxiv.org/abs/math/0012198}.

\bibitem[DR15]{hall}
Bangming Deng and Shiquan Ruan.
\newblock {Hall polynomials for tame type}, 2015.
\newblock \url{https://arxiv.org/abs/1512.03504}.

\bibitem[HP11]{pattern}
Zolt\'an Halasi and P\'eter~P. P\'alfy.
\newblock The number of conjugacy classes in pattern groups is not a polynomial function, 2011.
\newblock \url{https://doi.org/10.1515/jgt.2010.081}.

\bibitem[HP22]{prior}
Lucien Hennecart and Nikolai Perry.
\newblock A quiver analogue of {Higman}'s conjecture, 2022.
\newblock \url{https://arxiv.org/abs/2208.07738}.

\bibitem[Moz19]{moz}
Sergey Mozgovoy.
\newblock Commuting matrices and volumes of linear stacks, 2019.
\newblock \url{https://arxiv.org/abs/1901.00690}.

\bibitem[{Nil}26]{nil}
{Nilradical}.
\newblock Growth and polynomiality of unitriangular class numbers, 2026.
\newblock Research draft, 15 December, \url{https://nilradical.ai/results/higman/}.

\end{thebibliography}
\end{document}